\documentclass[11pt]{article}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\newcommand{\tri}{\mathcal T}
\title{Mode-Resolved Charged Waves for Separating Stationary Cylindrical Geometry from Matter: Exact Rank, Absolute-Scale Rulers and Finite Ramp Tags}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: 0009-0004-1291-515X}
\date{QCSR-E, Revision 5 \quad December 27, 2026}
\hypersetup{pdftitle={Mode-Resolved Charged Waves for Separating Stationary Cylindrical Geometry from Matter: Exact Rank, Absolute-Scale Rulers and Finite Ramp Tags},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
Can coherent charged waves separate stationary cylindrical geometry from electromagnetic and ordinary matter when the common scalar mass shift is unknown and merely continuous? We derive exact mode equations in a calibrated optical coordinate and prove a nonlinear causal comparison of first and second signed coefficient primitives, retaining the temporal square and true radial curvature. At unit axial scale, a fixed finite menu determines all physical fields exactly if and only if its rows $(1,m,m^2,l^2)$ have rank four; deficient menus admit flat/nonflat same-operator aliases. Complete fixed menus have sharp deterministic waveform sup-loss risks $\delta^{2/3}$ for drift and effective temporal potential and $\sqrt\delta$ for lapse, radius and both true electromagnetic potentials, including a nonzero drift-plateau lower pair. The ordinary scalar is exactly identifiable but lacks uniform sup consistency at any positive noise. With unknown axial scale, one mass admits a whole-map conformal/material ambiguity. Two known mass-squared labels with positive gap $\Delta$ give exact completeness if and only if $(1,m,m^2,l^2,\mu)$ has rank five; a canonical design has sharp separate and joint absolute-scale risks $\min(1,\sqrt{\delta/\Delta})$. At equal mass and charge, a specified two-curvature-coupling design gives sharp separate and joint scale risks $\min\{1,\max(\sqrt\delta,\delta/\Delta_\xi)\}$ for positive gap $\Delta_\xi$, with a whole-map alias at zero gap. We prove exact completeness for every fixed legal equal-mass curvature menu: all seven physical fields, or just the three absolute scales jointly, are determined if and only if $(1,m,m^2,l^2,\xi-\xi_0)$ has rank five. In every deficient design a geometric null is realized by simultaneous mirrored ratio and mean-log-scale perturbations with an exact weighted-curvature contrast and one retuned common scalar per world. A common reference plateau removes exceptional ratio cancellation. The smooth two-zero-moment profile gives nonzero first- or cubic-order normal proper-width contrast, ruling out even unmarked isometries of the finite cylinders with radial boundaries, in addition to ordinary scalar curvature differences at calibrated points. These are exact aliases within the stated physical slack. For the canonical five curvature channels at fixed positive gap we further bound the separate and joint absolute-scale minimax risks from $n$ predetermined exact ramp tags per channel between $c(n+1)^{-2}$ and $C(n+1)^{-4/3}$, using an exact physical Borsuk--Ulam alias and an averaged signed Wronskian without a scalar continuity modulus. The lower bound applies to every predetermined design; a common uniform grid gives the upper bound. With known flat optical ratios and zero shift, still allowing unknown electromagnetic fields and continuous material, the sharp risk is $\Theta((n+1)^{-2})$. The full-prior exponent remains open. No sharp noisy finite-tag result, arbitrary-menu quantitative stability, general metric classification, extension or horizon isometry claim, or available probe species is implied.
\end{abstract}

\section{Question and context}
Can a charged wave separate stationary geometry from both electromagnetic and ordinary matter without an independently measured scalar? In a cylinder with known lapse and radius, signed angular responses suffice to resolve the angular drift and two electromagnetic potentials even in the presence of a shared rough scalar \cite{qcsrd}. Once lapse and radius are unknown, two more independent spectral weights enter the wave operator. For all three experiments we seek the exact minimum of labeled mode records, not the minimum of scalar real numbers in arbitrary measurement schemes. In the equal-mass curvature experiment, the fifth coefficient is a constrained geometric differential response, so necessity is not a consequence of algebraic rank alone. We distinguish exact completeness for a fixed menu from the sharp absolute-scale stability of the canonical design.

Characteristic boundary control provides a broader framework for hyperbolic inverse problems. Eskin's local characteristic-surface construction \cite{eskin2006}, subsequent time-dependent inverse result \cite{eskinGauge}, and stationary geometric formulation \cite{eskin2010} use boundary Dirichlet-to-Neumann operators and address coordinate and gauge freedom; the geometric work also addresses propagation in moving media and horizons. Bellassoued and Ben A\"icha \cite{bell2017,bell2019} study first-order or simultaneous vector/scalar coefficient stability via electromagnetic reduction in non-self-adjoint hyperbolic inverse problems, with different regularity and boundary data. These are not results on the minimum number of Fourier sectors for the present fixed calibration. Conversely a known ramp in a single stationary sector encodes the sector's impulse response by two distributional time derivatives (including the known front); exact ramp recovery is not inherently stronger than sector DN recovery. Our distinct claim is a finite mode-rank criterion, exact physical aliases and matching waveform-error exponents under the stated rough scalar prior. This is a comparison of observation contracts, not an exhaustive priority claim. Sections~2--9 retain the original unit-axial experiment and its independent rates; Sections~\ref{axial}--\ref{axscope} remove the axial ruler using two known mass-squared labels. Section~\ref{curruler} asks a distinct question: can a known curvature-response contrast at equal mass separate the same material alias with a stronger joint gap/noise law? It retains the original canonical-design theorem and proof, with the common rough scalar, Lorentzian curvature identity, anchored integration and two exact physical lower mechanisms. Section~\ref{currank} closes the remaining exact-design question for arbitrary fixed legal menus under that curvature prior: it proves rank necessity by a constrained mirrored metric lift, a common scalar retune and a finite-cylinder intrinsic width witness, including the exceptional ratio-only case. The preceding section's local sufficiency-only scope describes its own canonical theorem, not the exact converse proved separately. The local exclusions of finite tags in the earlier sections are retained for their respective continuous-observation theorems. Section~\ref{finitetags} changes only the canonical curvature observation contract to finitely many predetermined exact ramp times. Its lower and upper exponents do not match on the full prior; the fixed-flat-ratios, zero-shift subclass has a matching law without calibrating material or electromagnetic fields. All three rank criteria apply to their respective priors. The arbitrary-menu theorem is exact only; it does not generalize the earlier gap/noise laws or classify unrestricted spacetime isometries.

We build on the continuous complex primitive theorem of QCSR-D Rev4 \cite{qcsrd}; its proof is included here, faithfully adapted from its root characteristic and bilinear sections and its complex diagonal-separation lemma. The present work is a separate variable-geometry branch, not a replacement for D's fixed-geometry charge-uniform or finite-tag results.

\section{Calibrated physical experiment}\label{physical}
Let $x\in[0,L]$, $L>0$, with fixed positive inner and outer collars leaving a nonempty open free interval. Let $\phi$ have period $2\pi$ and $z$ period $Z_{\rm per}>0$. The metric and external one-form are
\begin{equation}\label{metric}
 g=N(x)^2(-dt^2+dx^2)+R(x)^2(d\phi-\Omega(x)dt)^2+dz^2,
 \qquad A=\Phi(x)dt+\Psi(x)d\phi .
\end{equation}
The calibrated axial metric coefficient is exactly one, not an unknown field. The five real functions $(N,R,\Omega,\Phi,\Psi)$ have fixed uniform $C^2$ jet caps, and equal $(1,R_0,0,0,0)$ on both collars, with $R_0>0$. The positive lapse and radius are near their baseline and uniformly bounded away from zero. Require $R|\Omega|<N$. Fix charge $q\ne0$ and mass coefficient $\mu>0$ (not its square). The real scalar $V$ is continuous with a fixed positive sup cap and $\mu+V>0$, shared by all modes within a world. It may differ between worlds. There is no uniform derivative or continuity modulus for $V$. One may also impose zero scalar collars: all lower constructions satisfy that condition.

For the necessity and lower risk statements assume nondegenerate product slack: a fixed $C^2$ product neighborhood of smooth collar-supported perturbations about the baseline of the five fields, and a positive $C^0$ sup neighborhood of zero for $V$ subject to mass positivity, are admissible. Smooth perturbations need not have derivative bounds above order two; scalar compensation with small but nonvanishing sup norm is allowed. This is essential, not a claim for the prior $V=0$.

The boundary clock, optical coordinate, periods, gauge and complex phase are calibrated. In particular $A_x=A_z=0$ is part of the model. We compare actual fields at the same calibrated coordinate, without frame shifts, unknown gauge transformations or changes of angular or axial scale. The potentials and metric are external coefficients, not solutions of coupled gravitational or electromagnetic equations.

\subsection{Exact charged Klein--Gordon reduction}
Let $D_\alpha=\partial_\alpha-iqA_\alpha$. The charged complex field $U$ obeys
\begin{equation}
 |g|^{-1/2}D_\alpha(|g|^{1/2}g^{\alpha\beta}D_\beta U)-(\mu+V)U=0 .
\end{equation}
The $(t,\phi)$ block has entries $(-N^2+R^2\Omega^2,-R^2\Omega,R^2)$, determinant $-N^2R^2$. Hence $\sqrt{|g|}=N^2R$ and
\[
 g^{tt}=-N^{-2},\quad g^{t\phi}=-\Omega N^{-2},\quad
 g^{\phi\phi}=R^{-2}-\Omega^2N^{-2},\quad g^{xx}=N^{-2},\quad g^{zz}=1 .
\]
After multiplication by $N^2$ the equation becomes
\[
 -(D_t+\Omega D_\phi)^2U+R^{-1}\partial_x(R\partial_x U)
 +N^2R^{-2}D_\phi^2 U+N^2\partial_z^2 U-N^2(\mu+V)U=0 .
\]
The temporal and angular derivatives commute because the coefficients depend only on $x$; no analogous commutation with $\partial_x$ is assumed. The radial divergence row is precisely $R$, so no lapse derivative remains in it.

For a harmonic $e^{i(m\phi+lz)}w(x,t)$, $m\in\mathbb Z$, $l\in(2\pi/Z_{\rm per})\mathbb Z$, put $s=\sqrt R$, $u=(s/\sqrt{R_0})w$, and
\begin{equation}\label{bphys}
 W=\Phi+\Omega\Psi,\qquad B_m=m\Omega-qW .
\end{equation}
Then $D_t+\Omega D_\phi$ acts as $\partial_t+iB_m$, $D_\phi$ as $i(m-q\Psi)$, and
$R^{-1}(Rw_x)_x=(\sqrt{R_0}/s)(u_{xx}-(s''/s)u)$. Thus
\begin{align}
 u_{tt}-u_{xx}+2iB_m u_t+(Q_{ml}-B_m^2)u&=0,\
 Q_{ml}&=\frac{s''}{s}+N^2\left[\mu+V+l^2+\frac{(m-q\Psi)^2}{R^2}\right].\label{qphys}
\end{align}
Here $Q_{ml}$ is real before subtraction of the full temporal square. It is continuous and uniformly sup-bounded for a fixed finite menu. The true radial curvature $s''/s$ can be rough and is retained exactly. $B_m$ is real, collar-zero and uniformly $C^2$-bounded. These are precisely the assumptions of our causal lemma below; no positivity of $Q_{ml}$ is required.

\subsection{One ramp and the physical normal}
Take a fixed finite distinct menu $\mathcal M$ of pairs $(m,l)$ and known nonzero amplitudes $a_{ml}$. The single Dirichlet drive is
\[
 U(0,t,\phi,z)=f(t)\sum_{(m,l)\in\mathcal M}a_{ml}e^{i(m\phi+lz)},
\]
where $f(t)=0$ for $t<0$, $f(t)=t$ on $[0,2L]$, and a fixed later smooth taper makes $f$ compactly supported in $H^1$. Each normalized radial mode solves the same Dirichlet ramp $u(0,t)=f(t)$. Prescribe zero past and transparent continuation to the half-line: continue the five smooth coefficients at their collar baseline, and $V$ continuously and boundedly, e.g. constant. The characteristic radial speed is one.

At the inner collar $N=1,R=R_0,R'=0,A_x=0$. The calibrated positive-$x$ unit normal derivative is $N^{-1}D_x$ (the opposite outward normal can be corrected by its known sign). Fourier projection of this physical normal by normalized periodic measure, divided by $a_{ml}$, gives exactly $u_x(0,t)$. Using physical surface measure gives the same result after dividing by known area. This removes any unknown normal factor from the Liouville transform. The records are independent labeled complex measurements of the same charged field: conjugation reverses the charge, so signed modes are not redundant conjugate readouts. We subtract the known direct ramp front, defining
\begin{equation}\label{record}
 F_{ml}(t)=u_x(0,t)+f'(t),\qquad 0\le t\le 2L,
\end{equation}
with the right-hand convention at zero. The causal construction below proves finite energy, uniqueness, continuity of this residual and exterior independence through the endpoint $2L$; no derivative of measured data is needed.

\section{Identifiability and optimal precision: statements}\label{statements}
Write $M$ for the real matrix with a row $(1,m,m^2,l^2)$ per mode. Call a menu complete if its noiseless records uniquely identify all six physical fields. In the deterministic error contract, each real and imaginary component of \eqref{record} is observed on the full interval with additive error bounded by $\delta$ in sup norm. Let $Y$ be the vector of exact records and $\mathcal R_G(\delta)=\inf_{\widehat G}\sup_{\text{world},\,\|e\|_{\max,\infty}\le\delta}\norm{\widehat G(Y+e)-G}$ the separate minimax risk for field $G$.

\begin{theorem}[Minimal complete mode design]\label{thmrank}
Under the stated nondegenerate prior, a fixed finite distinct labeled menu is complete if and only if $\operatorname{rank} M=4$. In particular four modes are necessary and sufficient, for example $(0,0),(k,0),(-k,0),(0,l_1)$ for nonzero allowed $k,l_1$. For every deficient menu there are two admissible worlds, one flat and one nonflat, with identical reduced operators in every measured sector, not only identical ramp responses.
\end{theorem}
\begin{theorem}[Sharp continuous-waveform risks]\label{thmrisk}
For each fixed complete menu and fixed nonzero charge, under the same slack hypothesis, as $\delta\downarrow0$ through positive values,
\begin{align*}
 \mathcal R_\Omega(\delta),\ \mathcal R_W(\delta)&\asymp\delta^{2/3},\\
 \mathcal R_N(\delta),\ \mathcal R_R(\delta),\ \mathcal R_\Psi(\delta),\ \mathcal R_\Phi(\delta)&\asymp\delta^{1/2}.
\end{align*}
Each comparison has its own positive constants. Equivalently the orders for all positive noise are $\min(1,\delta^p)$ with the indicated $p$ and prior-dependent constants. All risks vanish at zero noise. The ordinary scalar has $\mathcal R_V(0)=0$ but $\mathcal R_V(\delta)\asymp1$ for every $\delta>0$.
\end{theorem}
The proof first establishes the generic single-channel exact comparison, then solves the algebraic physical inversion, constructs nonlinear aliases, and proves the upper and matching lower moduli. All constants may depend on the fixed prior, lengths, charge and mode menu; no joint charge or growing-menu asymptotic is asserted.

\section{Phase-normalized causal kernel}\label{kernel}
The following two sections reproduce the continuous causal argument of the authenticated QCSR-D Rev4 source \cite{qcsrd}, adapted to an arbitrary reduced channel. For these sections only use local notation $\beta=B_m$, $Q=Q_{ml}$, $a=i\beta$, $b=Q+a^2$, $c=Q+a'$. In the inherited kernel notation, $A$ denotes the scalar front phase, $B$ the tail, $W$ the convolution Wronskian and $N$ an averaged kernel (not the physical one-form, potential, or lapse). The reduced operator is $\mathcal L=\partial_t^2-\partial_x^2+2a\partial_t+b$. The coefficients have bounded $C^2$ jets of imaginary $a$ and a continuous real sup-bounded $Q$.
Throughout the proof bounds are uniform over these caps and the fixed horizon; no constant uses a derivative or continuity modulus of $Q$.

\subsection{Front and Goursat equation}
Introduce only as a proof device the auxiliary impulse distribution
\[
 G(x,t)=A(x)\delta_0(t-x)+\mathbf 1_{t\ge x}B(x,t),
 \qquad A(x)=\exp\left(-\int_0^x a(r)\dd r\right).
\]
In applying $\mathcal L$ to the front the $\delta''$ terms cancel; the $\delta'$ coefficient $2(A'+aA)$ vanishes. The remaining $\delta$ coefficient is $bA-A''=cA$ since $A''=(a^2-a')A$. The step tail contributes $2(B_t+B_x+aB)$ on the front. Thus the front datum is
\[
 B(x,x)=A(x)d_0(x),\quad d_0(x)=-\tfrac12\int_0^x c(r)\dd r,
 \qquad B(0,t)=0.
\]
For $u=(t+x)/2$, $v=(t-x)/2$, set
$K(u,v)=B(u-v,u+v)=A(u-v)T(u,v)$.
The tail equation is $K_{uv}+a(K_u+K_v)+bK=0$.
Using $A_u=-aA$, $A_v=aA$, $A_{uv}=(a'-a^2)A$, where the coefficient arguments are $u-v$, yields exactly
\begin{equation}\label{goursat}
 T_{uv}+2a(u-v)T_u+c(u-v)T=0,\qquad
 T(u,0)=d_0(u),\quad T(v,v)=0 .
\end{equation}
The characteristic triangle is $\tri=\{0\le v\le u\le L\}$. The same construction works on larger bounded triangles as needed to define the causal continuation.

\subsection{Existence and full first-partial control}
Define
\[
 J=T_u,\qquad M(u,v)=\exp\left(-2\int_{u-v}^u a(r)\dd r\right),
 \qquad E(u;v,\beta)=M(u,v)/M(u,\beta).
\]
Integrating the fixed-$u$ equation for $J_v$ in \eqref{goursat} gives
\begin{align}
 J(u,v)&=-\tfrac12M(u,v)c(u)-
 \int_0^v E(u;v,\beta)c(u-\beta)T(u,\beta)\dd\beta,\label{J}\\
 T(u,v)&=\int_v^u J(\alpha,v)\dd\alpha.\label{T}
\end{align}
Insert \eqref{T} into \eqref{J}. This is a single linear integral equation for continuous $J$ on the closed triangle. Since $|M|=|E|=1$, its homogeneous operator $\mathcal V$ obeys
\[
 |(\mathcal V J)(u,v)|\le \norm c L\int_0^v
 \sup_{\beta\le\alpha\le L}|J(\alpha,\beta)|\dd\beta.
\]
Its $n$th power has sup norm at most $(\norm c L^2)^n/n!$. The Neumann series converges uniformly; iterating the homogeneous equation gives uniqueness. This supplies uniform bounds for $J,T$. Moreover
\begin{align}
 T_u&=J, & J_v&=-2a(u-v)J-c(u-v)T,\
 T_v(u,v)&=-J(v,v)+\int_v^u J_v(\alpha,v)\dd\alpha.\label{Tv}
\end{align}
Thus $T$, both first partials and the mixed partial $T_{uv}=J_v$ are continuous and uniformly bounded on the closed triangle, with edge derivatives interpreted one-sided. The corresponding $K$ partials follow by multiplication by $A(u-v)$. All converge uniformly under uniform convergence of $a,c$: the difference equation has forcing converging to zero and the same uniformly bounded inverse; then the derivative formulas give convergence.

The phase derivatives needed subsequently are
\begin{align}
 M_u&=-2[a(u)-a(u-v)]M,\qquad M_v=-2a(u-v)M,\\
 E_u&=M_u(u,v)/M(u,\beta)-E M_u(u,\beta)/M(u,\beta),\\
 E_\beta&=2a(u-\beta)E .
\end{align}
In particular the diagonal derivative of $M(v,v)$ is $-2a(v)M(v,v)$. These expressions are uniformly bounded and converge uniformly under the same coefficient convergence.

\subsection{Pure derivatives and explicit regular remainders}
Temporarily assume smooth coefficients. Differentiation of \eqref{J} in $u$ gives the uncontrolled boundary term $-M(u,v)c'(u)/2$ and the singular integral $-\int_0^v E c'(u-\beta)T\dd\beta$. Exactly,
\[
 -\int_0^v E c'(u-\beta)T\dd\beta
 =[EcT]_0^v-\int_0^v c(E_\beta T+ET_v)\dd\beta,
\]
where $c=c(u-\beta)$, $T=T(u,\beta)$ and the $E$ arguments are as in \eqref{J}. The lower boundary of this bracket is retained. Hence
\begin{align}
 T_{uu}&=-\tfrac12M(u,v)c'(u)+R_u(u,v),\
 R_u&=-\tfrac12M_u c(u)+[EcT]_0^v\notag\\
 &\quad-\int_0^v c(E_uT+ET_u+E_\beta T+ET_v)\dd\beta.\label{Ru}
\end{align}
For the other pure derivative \eqref{Tv} yields, with the full diagonal chain rule,
\begin{align}
 T_{vv}&=-J_u(v,v)-2J_v(v,v)+\int_v^u J_{vv}(\alpha,v)\dd\alpha,\
 J_{vv}(\alpha,v)&=2a'(\alpha-v)J-2a(\alpha-v)J_v\notag\\
 &\quad+c'(\alpha-v)T-c(\alpha-v)T_v.
\end{align}
One occurrence of $J_v(v,v)$ comes from differentiating the diagonal and the other from the moving lower limit. Integrate the $c'$ term:
\[
 \int_v^u c'(\alpha-v)T(\alpha,v)\dd\alpha
 =[c(\alpha-v)T(\alpha,v)]_v^u
 -\int_v^u c(\alpha-v)J(\alpha,v)\dd\alpha.
\]
The lower term vanishes because $T(v,v)=0$, not because $c(0)=0$. Thus
\begin{align}
 T_{vv}&=\tfrac12M(v,v)c'(v)+R_v(u,v),\
 R_v&=-R_u(v,v)-2J_v(v,v)+[cT]_v^u\notag\\
 &\quad+\int_v^u(2a'J-2aJ_v-cT_v-cJ)\dd\alpha,\label{Rv}
\end{align}
with spatial coefficient arguments $\alpha-v$ in the last line. The two remainders \eqref{Ru}--\eqref{Rv} contain only bounded terms based on first partials, phase derivatives, and the fixed jets of $a$. In particular they converge uniformly when $a$ converges in $C^2$ and $Q$ uniformly. Multiplying by $A$ gives
\begin{align}
 K_{uu}&=-\tfrac12 A(u-v)M(u,v)c'(u)+\widetilde R_u,\
 K_{vv}&=\tfrac12 A(u-v)M(v,v)c'(v)+\widetilde R_v,\label{Kpure}
\end{align}
where $\widetilde R_u=A R_u+2A_uT_u+A_{uu}T$ and
$\widetilde R_v=A R_v+2A_vT_v+A_{vv}T$. The mixed derivative is bounded from the tail equation. This is not a uniform bound on the raw pure derivatives: for instance at $v=0$ the first displayed singular term need not be bounded uniformly. The key is to average exactly before taking the rough limit.

\subsection{Physical solution and boundary trace}
The causal convolution $w=G*f$ gives, for $t\ge x$,
\begin{equation}\label{solution}
 w(x,t)=A(x)f(t-x)+\int_x^t B(x,\tau)f(t-\tau)\dd\tau,
\end{equation}
and zero otherwise. The front and characteristic equations prove the distributional PDE for smooth coefficients, and uniform first-partial convergence under smooth approximation proves it for continuous $Q$. The support at each time is $x\le t$. Bounded first partials of the tail, the continuous front $f(0)=0$, and $f\in H^1$ give finite local first-derivative energy on bounded time intervals, with finite periodic angular and axial volume and fixed smooth mode dependence. The zero-boundary difference of two solutions with the same coefficients has auxiliary positive energy
\[
 \mathcal E(t)=\tfrac12\int_0^\infty
 (|w_t|^2+|w_x|^2+\kappa|w|^2)\dd x,\qquad\kappa>0.
\]
The real contribution of $2aw_t$ to its time derivative is zero because $a$ is imaginary. The remaining term, $\operatorname{Re}\int(\kappa-b)w\overline{w_t}\dd x$, is bounded by a fixed multiple of $\mathcal E$; boundary fluxes vanish for homogeneous boundary data and causal support. Gronwall with zero past proves uniqueness (the energy identity extends by approximation). This justifies the zero-past no-incoming solution, not an impulsive physical experiment.

At $x=0$, $A(0)=1$, $A'(0)=0$ by the collar, and the moving lower-limit term $-B(0,0)f(t)$ vanishes. From \eqref{solution},
\begin{equation}\label{F}
 F(t)=\int_0^t B_x(0,\tau)f(t-\tau)\dd\tau
\end{equation}
is continuous with right value zero at $t=0$. When $a=0$ the same formula holds with $A=1$.

\section{Exact bilinear identity and averaged kernel estimates}
\subsection{Two-world causal Wronskian}
First assume smooth coefficients. With $G_1,G_2$ the respective kernels of Section~\ref{kernel}, define the bilinear time-convolution Wronskian
\[
 W=G_{1,x}*G_2-G_1*G_{2,x}.
\]
Convolution is well defined on bounded time intervals by causal support; it is not a product of distributions or a Hermitian pairing. The spatial cross terms cancel and $G_{j,xx}=G_{j,tt}+2a_jG_{j,t}+b_jG_j$ yields
\begin{equation}\label{W}
 W_x=2(a_1-a_2)\partial_t(G_1*G_2)+(b_1-b_2)G_1*G_2 .
\end{equation}
The second time derivatives cancel by commutation with convolution. At $x=0$, $G_j=\delta_0$, so $W(0)*f=F_1-F_2$. At any terminal $X>L$ the convolution $W(X)*f$ is supported in $t\ge2X$ and hence vanishes in a neighborhood of the observation interval. Integrate \eqref{W} from $0$ to $X$, convolve with $f$, and transfer the time derivative to the known input $f'$. At $t=2y$ put
\[
 N(y,x)=(G_1*G_2*f)(x,2y),\qquad
 M_0(y,x)=(G_1*G_2*f')(x,2y),\qquad 0\le x\le y\le L .
\]
Since $a_j=i\beta_j$ and $b_1-b_2=Q_1-Q_2-(\beta_1+\beta_2)(\beta_1-\beta_2)$, the single-channel contrast satisfies
\begin{align}
 D(y)&=-\int_0^y\big[(\beta_1-\beta_2)(x)S(y,x)
                      +(Q_1-Q_2)(x)N(y,x)\big]\dd x,\label{D1}\\
 S(y,x)&=2iM_0(y,x)-(\beta_1+\beta_2)(x)N(y,x).\label{S}
\end{align}
The real quadratic temporal-square term is included exactly. The minus sign comes from the zero terminal convolution. The step in $f'$ has no Dirac mass (the ramp is continuous), and its convention on the single diagonal point is immaterial for integration in $x$. Values of $M_0$ on the diagonal in the following proof refer to its interior continuous extension on the triangle, not a claim that the step outside the triangle is continuous.

\subsection{Both scattering tails and diagonal data}
At fixed $y$ write $d=y-x$, $s=2d$, $C_0(x)=A_1(x)A_2(x)$, and
\[
 K_j^\theta=K_j(x+d\theta,d\theta),\qquad
 U(\theta)=A_1(x)K_2^\theta+A_2(x)K_1^\theta,qquad
 Z(\theta,\eta)=K_1^\theta K_2^\eta,
\]
where $\Sigma=\{\theta,\eta\ge0:\theta+\eta\le1\}$. The delta--delta part of $N$ is $sC_0$. In excess times above $2x$, the two single-tail terms integrate
$(s-r)[A_1 B_2(x,x+r)+A_2 B_1(x,x+r)]$ over $0\le r\le s$. The double-tail component integrates
$(s-r-r')B_1(x,x+r)B_2(x,x+r')$ over the simplex of nonnegative $r,r'$ with $r+r'\le s$. Scaling $r=s\theta,r'=s\eta$ and replacing the ramp by its derivative for $M_0$ gives
\begin{align}
 N &=sC_0+s^2\int_0^1(1-\theta)U(\theta)\dd\theta
      +s^3\int_\Sigma(1-\theta-\eta)Z(\theta,\eta)\dd\theta\dd\eta,\label{N}\\
 M_0&=C_0+s\int_0^1 U(\theta)\dd\theta
      +s^2\int_\Sigma Z(\theta,\eta)\dd\theta\dd\eta.\label{M0}
\end{align}
In particular both single-tail phase factors and the product tail are present. The integration domains are fixed, and at fixed $y$,
\[
 \partial_x K_j^\theta=\mathcal D_\theta K_j,qquad
 \mathcal D_\theta=(1-\theta)\partial_u-\theta\partial_v .
\]
First derivatives in $x$ of \eqref{N}--\eqref{M0} therefore use only bounded $A,A',K,K_u,K_v$. These formulas extend continuously to $x=y$ and give
\begin{equation}\label{diagonal}
 N(y,y)=0,\qquad N_x(y,y)=-2C_0(y),\qquad M_0(y,y)=C_0(y).
\end{equation}

\subsection{Rough-coefficient cancellation in the second derivative of the ramp average}
The remaining issue for the continuous-record argument is a uniform $N_{xx}$ bound; no second derivative of $M_0$ is needed in that argument. For smooth coefficients \eqref{Kpure} implies
\begin{align}
 (K_j^\theta)_{xx}
 &=-\tfrac12(1-\theta)^2 A_j(x)M_j(u,v)c_j'(x+d\theta)\notag\\
 &\quad+\tfrac12\theta^2 A_j(x)M_j(v,v)c_j'(d\theta)+R_j^\theta,
 \label{sing}
\end{align}
where $(u,v)=(x+d\theta,d\theta)$ and
$R_j^\theta=(1-\theta)^2\widetilde R_u-2\theta(1-\theta)K_{uv}
+\theta^2\widetilde R_v$ with world-$j$ quantities at $(u,v)$.
All these remainders are uniformly bounded. Differentiation of the exterior phases in the single-tail terms adds only bounded contributions.

Consider the potentially singular terms in the single-tail integral of \eqref{N}. Their weights, apart from signs and factors $1/2$, are
\[
 (1-\theta)^3 A_{3-j}(x)A_j(x)M_j(u,v),\qquad
 (1-\theta)\theta^2 A_{3-j}(x)A_j(x)M_j(v,v).
\]
For the double-tail integral, hold $\eta$ fixed for the derivative of the first tail and use the corresponding weights
\[
 (1-\theta-\eta)(1-\theta)^2 A_1(x)M_1(u,v)K_2^\eta,\qquad
 (1-\theta-\eta)\theta^2 A_1(x)M_1(v,v)K_2^\eta.
\]
For the second tail exchange $\theta,\eta$ and the world labels. Cross products of first derivatives are bounded without cancellation. In each case the other-world factor is independent of the differentiated angle. The weights $W_\theta$ in these four types (write $W_\theta$ for a weight, not its derivative) and their angle derivatives $\partial_\theta W_\theta$ are uniformly bounded: differentiating $M$ along the angle costs at most $d(|M_u|+|M_v|)$, also when $M$ is evaluated on its diagonal.

For $d>0$, $r=x$ or $0$ and $B_*=1$ or $1-\eta$, the exact identity is
\begin{equation}\label{angleIBP}
 \int_0^{B_*} W_\theta c_j'(r+d\theta)\dd\theta
 =\frac{[W_\theta c_j(r+d\theta)]_0^{B_*}
 -\int_0^{B_*}(\partial_\theta W_\theta)c_j(r+d\theta)\dd\theta}{d}.
\end{equation}
The upper endpoint vanishes by its ramp weight. Crucially the lower-axis endpoint of the first singular term does not vanish in general: the single-tail weight at zero is $A_{3-j}(x)A_j(x)M_j(x,0)=C_0(x)$, and the double-tail weight for a first-tail derivative is $(1-\eta)A_1(x)K_2^\eta$ because $M_1(x,0)=1$. These multiply $-c_j(x)$ in the lower bracket; the other singular term has a factor $\theta^2$ and vanishes there. For a degenerate slice $B_*=0$, the bracket and integral are both zero. The bound is $O(d^{-1})$ uniformly in the slice, without division by slice length. Multiplying by the single-tail factor $s^2$ or double-tail factor $s^3$ yields respectively $O(d)$ and $O(d^2)$, including that nonzero lower contribution. Differentiating the prefactors produces only first-partial or zeroth-order terms; the front $sC_0$ has a bounded second derivative. Thus $N_{xx}$ is uniformly bounded despite an arbitrary $c'$ in the approximations. This averaging, rather than any pointwise bound on \eqref{sing}, is the crucial estimate.

\subsection{The closed triangle and rough limit}
For the actual rough world extend $a$ in $C^2$ (zero on the end collars) and $Q$ continuously to a larger compact interval and approximate by smooth imaginary $a_n$ in $C^2$ and smooth $Q_n$ uniformly. The approximating $a_n$ can be zero on slightly smaller collars. These auxiliary approximations need not be elements of the physical prior. Their bounds depend only on the prescribed caps; convergence for each fixed continuous $Q$ needs no common modulus across worlds. In particular $c_n=Q_n+a_n'$ converges uniformly.

Equations \eqref{J}--\eqref{Tv} give uniform convergence of the tails and first partials; the explicit remainders \eqref{Ru}--\eqref{Kpure} converge uniformly since all their regular factors do. For $d>0$ replace every occurrence of $c_n'$ in the differentiated averages by \eqref{angleIBP} before passing to the limit. The weight and its angle derivative converge uniformly by the phase and first-partial formulas. Since $s^2/d=4d$ and $s^3/d=8d^2$, the resulting singular contributions converge uniformly for $d\ge\epsilon>0$ and vanish uniformly as $d\downarrow0$. The regular differentiated terms converge uniformly on the full closed triangle. In particular at the diagonal,
\[
 N_{xx}(y,y)=-4C_0'(y)+4[A_1(y)K_2(y,0)+A_2(y)K_1(y,0)] .
\]
This follows from the front and the twice-differentiated $s^2$ prefactor; the double-tail terms and the averaged singular remainders vanish there. Hence $N_n,N_{n,x},N_{n,xx}$ all converge uniformly on $0\le x\le y\le L$. Passing the two fundamental-theorem-of-calculus identities along $x$ for each fixed $y$ to the limit proves that the actual $N$ has continuous first and second $x$ derivatives, one-sided at the edges. For $M_0$ only the first derivative is needed and converges directly by \eqref{M0}. At $y=0$ only the corner values enter the identity.

Equation \eqref{D1} also passes to these limits by \eqref{F}, \eqref{N} and \eqref{M0}. All coefficient arguments in a channel evaluation have $u=x+d\theta\le y$, $v\le u$; the nested variables in \eqref{J}--\eqref{T} satisfy $\beta\le\alpha\le u$, and all their spatial differences are nonnegative and at most $y$. The phase $A(x)$ itself uses only $[0,x]$. Thus the integrated contrast uses no exterior coefficients, including at $y=L$. For absolute records, \eqref{F} uses $u=v=\tau/2\le L$ and the same nested-argument property. The actual observed traces are independent of the transparent continuation. We have proved, for the continuous nuisance and on the full triangle,
\begin{equation}\label{bounds}
 |N|+|N_x|+|N_{xx}|+|M_0|+|(M_0)_x|\le C
\end{equation}
together with \eqref{diagonal}; no uncontrolled derivatives have been taken of the rough raw tail.

\section{Complex primitive separation}\label{primitive}
For a two-world contrast $\Delta G=G_1-G_2$, define real anchored primitives
\[
 P_G(y)=\int_0^y\Delta G(x)\dd x,\qquad H_G(y)=\int_0^y(y-x)\Delta G(x)\dd x .
\]
With the local kernel notation of Sections~\ref{kernel}--\ref{primitive}, we now complete the actual D Rev4 complex diagonal proof, without any neutral reference.
\begin{lemma}[Single complex ramp]\label{complexsplit}
For two real reduced coefficients $\beta,Q$ of the stated regularity and cap class, write $D(y)=F_1(2y)-F_2(2y)$. Then
\begin{equation}\label{equiv}
 c(\norm{P_\beta}+\norm{H_Q})\le\norm D\le C(\norm{P_\beta}+\norm{H_Q}).
\end{equation}
The constants are uniform over the two worlds and use no common modulus of continuity of $Q$.
\end{lemma}
\begin{proof}
By \eqref{diagonal},
\[
 S(y,y)=2iC_0(y),\qquad N(y,y)=0,\qquad N_x(y,y)=-2C_0(y),
\]
where $C_0(y)=\exp(-i\int_0^y(\beta_1+\beta_2)\dd x)$ has unit modulus. Integrate \eqref{D1} by parts once against $P_\beta'=\Delta\beta$ and twice against $H_Q''=\Delta Q$. At zero all anchored boundary terms vanish. At the upper endpoint the $H_Q'N$ term vanishes but the $-H_Q N_x$ term does not. With the overall negative sign from the causal terminal Wronskian,
\begin{align}
 D(y)&=-2iC_0(y)P_\beta(y)-2C_0(y)H_Q(y)\notag\\
 &\quad+\int_0^y P_\beta(x)S_x(y,x)\dd x
       -\int_0^y H_Q(x)N_{xx}(y,x)\dd x.\label{signed}
\end{align}
The kernel bound \eqref{bounds} and the fixed jets of $\beta$ bound $S_x$. Thus the triangle inequality yields the upper half. Multiplying by $\overline{C_0(y)}$ makes the two signed diagonal contributions orthogonal in the complex plane because the primitives are real. In particular
\[
 2\sqrt{P_\beta(y)^2+H_Q(y)^2}\le\norm D+
 C\int_0^y(|P_\beta(x)|+|H_Q(x)|)\dd x.
\]
The sum under the integral is bounded by $\sqrt2$ times the Euclidean norm. Integral Gronwall gives the lower half. At exact equality of records both real primitives vanish, and exact differentiation determines the two continuous coefficients everywhere. No small-phase or linearized hypothesis enters.
\end{proof}
Return now to physical notation: for each mode substitute $\beta=B_m$ and $Q=Q_{ml}$. The fixed-menu coefficient caps follow directly from \eqref{bphys}--\eqref{qphys}; the lemma handles the full curvature and rough scalar without differentiating either. The physical normal and ramp are exactly those proved in the kernel construction, so the estimate applies independently to each actual record.

\section{Complete mode designs and exact physical aliases}\label{rankproof}
Define the four real spatial coefficients
\begin{equation}\label{coef}
 Z=N^2,\quad T=N^2/R^2,\quad J=-2qT\Psi,\quad
 C=s''/s+Z(\mu+V)+q^2T\Psi^2 .
\end{equation}
Then
\begin{equation}\label{design}
 Q_{ml}=C+mJ+m^2T+l^2Z,\qquad B_m=m\Omega-qW .
\end{equation}
$T,Z$ have fixed positive lower bounds; $J,T,Z$ have fixed $C^2$ caps. Only $C$ can be rough. For the canonical four-mode menu the matrix in the order $(C,J,T,Z)$ is
\[
 \begin{pmatrix}
 1&0&0&0\\1&k&k^2&0\\1&-k&k^2&0\\1&0&0&l_1^2
 \end{pmatrix},\qquad \det=2k^3l_1^2\ne0 .
\]
From the exact reduced coefficients, recover
\begin{align*}
 C&=Q_{00},& J&=(Q_{k0}-Q_{-k,0})/(2k),\\
 T&=(Q_{k0}+Q_{-k,0}-2Q_{00})/(2k^2),&
 Z&=(Q_{0l_1}-Q_{00})/l_1^2,\\
 \Omega&=(B_k-B_{-k})/(2k),& W&=-B_0/q .
\end{align*}
For any rank-four menu a fixed left inverse of $M$ yields the four $Q$ coefficients. Rank four forces at least three angular indices (otherwise the first three columns span at most two dimensions), so two distinct $m$ suffice for $\Omega,W$. The physical inverse is
\begin{equation}\label{inverse}
 \begin{aligned}
 N&=\sqrt Z, & R&=\sqrt{Z/T},&
 \Psi&=-J/(2qT), & \Phi&=W-\Omega\Psi,\\
 V&=\frac{C-(\sqrt R)''/\sqrt R-q^2T\Psi^2}{Z}-\mu .
 \end{aligned}
\end{equation}
The second derivative is of an exact known $C^2$ radius, not an unstable numerical assumption. It determines the scalar everywhere including one-sided endpoints. Lemma~\ref{complexsplit} gives all reduced coefficients exactly. This proves sufficiency. Opposite axial signs alone are redundant; three distinct angular values are necessary for a complete menu and the axial-squared column must additionally be independent of $1,m,m^2$.

For necessity fix a deficient menu and a nonzero real null vector $d=(d_C,d_J,d_T,d_Z)$ of $M$. Choose a nonzero real $b_0\in C_c^\infty$ in the free interval. Starting from $(N,R,\Omega,\Phi,\Psi,V)=(1,R_0,0,0,0,0)$, prescribe a second world by
\begin{align}
 C&=\mu+\epsilon d_C b_0,& J&=\epsilon d_J b_0,\
 T&=R_0^{-2}+\epsilon d_T b_0,& Z&=1+\epsilon d_Z b_0,
\end{align}
and set
\begin{equation}\label{lift}
 N=\sqrt Z,\quad R=\sqrt{Z/T},\quad \Psi=-J/(2qT),\quad
 \Omega=\Phi=0,\quad V=\frac{C-(\sqrt R)''/\sqrt R-q^2T\Psi^2}{Z}-\mu .
\end{equation}
For fixed $d,b_0$ and sufficiently small nonzero $\epsilon$, the positive denominators remain bounded away from zero, all five smooth fields converge to baseline in $C^2$, and the scalar is smooth and $O(|\epsilon|)$ in sup norm. Indeed the second derivative of $\sqrt R$ is $O(|\epsilon|)$ by the fixed smooth profile and smooth composition. The collars, $R|\Omega|<N$, all prior caps and $\mu+V\ge\mu/2$ hold by slack. Importantly, this is one scalar per world chosen before examining the modes; it compensates the entire curvature in the original geometry.
For every selected pair,
\[
 \Delta B_m=0,\qquad
 Q_{ml}-(\mu+m^2/R_0^2+l^2)=\epsilon b_0(d_C+m d_J+m^2d_T+l^2d_Z)=0 .
\]
Both reduced differential operators, including $-B_m^2$, are literally identical. The same continuation and calibrated normal imply identical records even for arbitrary causal excitations in those sectors and all times.

In fact one can always choose a null direction changing the geometry. If at least two distinct angular indices occur, any nonzero null vector has $(d_T,d_Z)\ne(0,0)$: otherwise $d_C+m d_J=0$ at two distinct indices forces $d_C=d_J=0$. If all indices equal $m_0$, choose $d=(-m_0^2,0,1,0)$ regardless of axial frequencies. The empty menu permits $d_Z\ne0$. If $d_Z\ne0$ then $N$ varies, otherwise $d_T\ne0$ and $R$ varies. For these worlds $\Omega=0$. In proper radial distance $\xi=\int_0^x N(r)\dd r$ the metric is $-N(\xi)^2dt^2+\dd\xi^2+R(\xi)^2d\phi^2+dz^2$. Vanishing Riemann tensor would imply both radial sectional-curvature components proportional to $N_{\xi\xi}/N$ and $R_{\xi\xi}/R$ vanish (from the Christoffel symbols $\Gamma^\xi_{tt}=NN_\xi$, $\Gamma^t_{t\xi}=N_\xi/N$, $\Gamma^\xi_{\phi\phi}=-RR_\xi$, $\Gamma^\phi_{\phi\xi}=R_\xi/R$). Both functions would be affine in $\xi$ and the fixed collar forces them constant. At least one varies, so the second metric is not even locally flat everywhere, unlike the first. This establishes a distinct geometry rather than merely a potential or coordinate alias. The contrast need not be uniform over all possible menus; $\epsilon$ may depend on the fixed menu. Theorem~\ref{thmrank} follows.

\section{Sharp physical stability}\label{rates}
\subsection{Upper estimates via cancellation of coefficient primitives}
Fix a complete menu. Two worlds compatible with the same arbitrary noisy observation differ by at most $2\sqrt2\delta$ in the complex sup norm in each mode. Apply Lemma~\ref{complexsplit} separately to each contrast, then use the fixed left inverse of $M$ and the two-index inverse of the $B$ design. Thus
\begin{equation}\label{primupper}
 \norm{P_\Omega}+\norm{P_W}+\norm{H_C}+\norm{H_J}+\norm{H_T}+\norm{H_Z}\le C_1\delta .
\end{equation}
This cancels the shared rough $C$ at the coefficient-primitive level, including the entire radius curvature and weighted ordinary scalar; it does not subtract raw traces across different nonlinear Volterra kernels.

For any real $C^2$ contrast $g$ vanishing on the fixed collars, let $P,H$ be its first and second anchored primitives. At a point in the free interval take $h$ smaller than both collar widths. The centered first difference of $P$ divided by $2h$ is the uniform average of $g(x+v)$ over $[-h,h]$. The centered second difference of $H$ divided by $h^2$ is the triangular average
\[
 \frac1{h^2}\int_{-h}^h(h-|v|)g(x+v)\dd v .
\]
The even kernels have second moments $h^2/3$ and $h^2/6$ respectively. Taylor's remainder and cancellation of the odd term give
\[
 |g(x)|\le \norm P/h+\norm{g''}h^2/6,\qquad
 |g(x)|\le 4\norm H/h^2+\norm{g''}h^2/12 .
\]
On the collars $g=0$. Choose $h$ proportional to $\delta^{1/3}$ or $\delta^{1/4}$ for sufficiently small positive $\delta$. Uniform bounds on the $C^2$ jets of $W,J,T,Z$ follow from products and reciprocals of the capped functions with positive denominators. Consequently
\[
 \norm{\Delta\Omega}+\norm{\Delta W}\le C_2\delta^{2/3},\qquad
 \norm{\Delta J}+\norm{\Delta T}+\norm{\Delta Z}\le C_3\delta^{1/2}.
\]
The map $(Z,T,J)\mapsto(N,R,\Psi)$ in \eqref{inverse} is uniformly Lipschitz on a bounded positive-denominator domain with fixed nonzero charge. The physical temporal potential satisfies
\[
 \norm{\Delta\Phi}\le\norm{\Delta W}+\norm{\Psi_1}\norm{\Delta\Omega}
 +\norm{\Omega_2}\norm{\Delta\Psi}\le C_4\delta^{1/2}
\]
for small noise. Select any one compatible admissible world (arbitrary output if none exists). The true world is compatible, so this abstract deterministic estimator realizes the upper moduli simultaneously. No compactness, differentiating noisy data, or specific numerical inversion algorithm is assumed. Fixed sup caps handle larger noise.

\subsection{All-channel matching lower pairs in physical variables}
Choose $x_*$ in the free interval and a nonzero real $\psi\in C_c^\infty(-1,1)$. Let $\gamma>0$ be fixed small, and $0<h\le h_0$ with all supports strictly interior. Define the spatial test profiles
\[
 u_h(x)=\gamma h^2\psi'((x-x_*)/h),\qquad
 v_h(x)=\gamma h^2\psi''((x-x_*)/h).
\]
They have sup norms $\Theta(h^2)$, first derivatives $O(\gamma h)$ and second derivatives $O(\gamma)$. Their first and second anchored primitives, respectively, are exactly $\gamma h^3\psi((y-x_*)/h)$ and $\gamma h^4\psi((y-x_*)/h)$, including outside the support. Thus the needed mean and first-moment cancellations hold globally. These symbols are spatial perturbations, not the time-dependent wave. In the following each unspecified coefficient is at its baseline; all one-sided pairs are compared to the flat zero-potential, zero-scalar world.
\begin{enumerate}
\item \textbf{Angular drift.} Set $\Omega=u_h$, all other fields fixed. Then $W=0$, $\Delta B_m=mu_h$ and $\Delta Q_{ml}=0$. The full temporal square is included by Lemma~\ref{complexsplit}. All waveform distances are $O(h^3)$ and the drift separation is $\Theta(h^2)$.

\item \textbf{Effective temporal potential.} Set $\Phi=u_h$, $\Omega=\Psi=0$. Then $W=u_h$, $\Delta B_m=-qu_h$ and $\Delta Q_{ml}=0$. All distances are $O(h^3)$ and the $W$ separation is $\Theta(h^2)$.

\item \textbf{True lapse.} Set $Z=1+v_h$, $N=\sqrt Z$, $R=R_0$ and $V=\mu/Z-\mu$. Then $C=\mu$, $T=Z/R_0^2$, $\Delta B_m=0$, $\Delta Q_{ml}=(l^2+m^2/R_0^2)v_h$ exactly. Positive mass is $\mu/Z$, and $V=O(h^2)$. The lapse separation is $\Theta(h^2)$ and each distance $O(h^4)$.

\item \textbf{True radius.} Set $Z=1$, $T=R_0^{-2}+v_h$, $R=T^{-1/2}$ and $V=-s''/s$ with $s=T^{-1/4}$. Explicitly,
\[
 V=\frac14\frac{T''}{T}-\frac5{16}\left(\frac{T'}{T}\right)^2 .
\]
This is the full curvature compensation: $C=\mu$, $\Delta Q_{ml}=m^2v_h$, $\Delta B_m=0$. $T$ is bounded away from zero, $T''=O(\gamma)$ and $T'=O(\gamma h)$, hence $V=O(\gamma)$ uniformly, continuous and compactly supported. A fixed sufficiently small $\gamma$ ensures its positive sup cap and $\mu+V\ge\mu/2$; no shrinking $\gamma(h)$ or bound on higher scalar derivatives is needed. The $C^2$ jets of $R$ differ from baseline by at most $C\gamma$. Its separation is $\Theta(h^2)$ and all waveform distances are $O(h^4)$.

\item \textbf{True azimuthal potential.} Compare $\Psi_\pm=\pm v_h$ with $\Omega=\Phi=0$. $W=0$ and $B_m$ unchanged; the squared magnetic terms agree exactly, so $\Delta Q_{ml}=-4mqR_0^{-2}v_h$. The separation is $\Theta(h^2)$, all distances $O(h^4)$.

\item \textbf{True temporal potential.} In both worlds choose the same fixed smooth collar-supported $\Omega_0$ with a small \emph{nonzero constant plateau} around $x_*$ containing every support. Take $\Psi_\pm=\pm v_h$ and $\Phi_\pm=-\Omega_0\Psi_\pm$. Then $W=0$ in both worlds, $B_m=m\Omega_0$ is unchanged and $\Delta Q_{ml}=-4mqR_0^{-2}v_h$ as above. Both true potentials obey the independent jet caps (on the support the drift is constant); $R_0|\Omega_0|<1$ holds strictly. The actual temporal separation is $2|\Omega_0(x_*)|\norm{v_h}=\Theta(h^2)$ while the waveforms differ only by $O(h^4)$. Thus the slower rate is intrinsic, not just a consequence of using the product formula in the upper bound.
\end{enumerate}
All pairs obey fixed collars, positive mass and the scalar cap with a single scalar per world used for every mode. The fixed small bump amplitude and plateau are chosen in product slack. The full waveform distance estimates hold simultaneously for every member of any fixed finite menu by the upper half of \eqref{equiv}; they are not linearizations in the physical fields. Taking the coordinatewise midpoint of the two records gives an observation compatible with both worlds whenever the waveform differences are at most $2\delta$ per real component. Choose $h=\min(h_0,c\delta^{1/3})$ in pairs 1--2 and $h=\min(h_0,c\delta^{1/4})$ in pairs 3--6 with small fixed $c$. Any estimator errs by at least half the physical separation in one of the two worlds. This proves all matching lower moduli, including saturation. In particular no other fixed complete finite mode menu improves their exponents.

\subsection{Exactly identifiable scalar, nonvanishing noisy risk}
Even with all smooth fields fixed flat, let $V_h=\epsilon\psi''((x-x_*)/h)$ versus zero for fixed sufficiently small positive $\epsilon$. This smooth compact profile satisfies the scalar cap and $\mu+V_h\ge\mu/2$ uniformly. Its sup separation is the constant $\epsilon\norm{\psi''}>0$, while the second anchored primitive is $\epsilon h^2\psi((y-x_*)/h)$. Therefore all $B_m$ are unchanged, all $Q$ contrasts equal $V_h$, and the full finite-menu distance tends to zero as $O(h^2)$. At every positive $\delta$ choose sufficiently small $h$ and use the midpoint to obtain a fixed nonzero lower risk. The prior cap bounds the upper risk by a constant, while at zero noise exact recovery in \eqref{inverse} has zero risk. The lack of a common continuity modulus permits this discontinuity. Together these results prove Theorem~\ref{thmrisk}.

\section{Interpretation, reproducibility and limits of the unit-axial experiment}
The modal algebra isolates the lapse from the coefficient of $l^2$ and the circumferential scale from the coefficient of $m^2$ after the common scalar is canceled. The angular-odd term separates the azimuthal potential, and the affine temporal coefficient separates the shift and effective scalar-in-time potential. The radial curvature is no surrogate or discarded term: it lies in the common scalar coefficient and is recovered exactly only after the radius itself is known. This is why a merely bounded continuous shared mass shift obstructs deficient menus and permits the sharp radius and scalar lower pairs. A prior with fixed ordinary scalar or stronger uniform smoothness requires separate analysis.

The predecessor D Rev4 \cite{qcsrd} has known $N=1$, $R=R_0$ and its signed charged pair resolves drift and electromagnetic potentials. Here a larger physical geometry forces the four-mode rank test. The continuous complex primitive lemma is the same analytic mechanism, now with the true variable-radius curvature. We have reproduced the exact proof including the two single scattering contributions, double scattering term, lower-axis boundary terms, rough limit and signed Wronskian. The finite-tag magnetic/electric gate of D is not closed or used here.

In the preparation of Rev1, the originating E01 R01 research record and independent E01 R02 analytic PASS were authenticated against the then-supplied author archive. R02 independently checked the reduction, physical boundary calibration, rough kernel and moving lower axes, exact alias admissibility and all risk quantifiers, including the stronger geometry-changing null direction. The two original SymPy checkers accompany this manuscript unchanged. R01 checks the inverse metric, radial transform, front, determinant, 75 illustrative deficient menus, exact physical compensation and moments; R02 checks the coframe, curvature, first-coefficient tails and both lower axes, signed integration by parts, 108 deficient and 147 complete illustrative menus, asymmetric moments and physical contrasts. All ten D Rev4 diagnostics were also replayed in preparing Rev1. The diagnostics are exact algebra checks (including a scoped predecessor oscillatory moment check), not PDE discretizations or proofs of uniform inequalities; the analytic proofs above establish the universal quantifiers. See the README and Closure for hashes, build and checker instructions. No private input bundle is needed to compile or execute the default checks.

The preceding unit-axial theorems are restricted to a unit axial scale, stationary optical cylindrical ansatz, fixed calibrated phases and gauge, nonzero known charge, fixed finite labeled mode menu, coherent complex normal records of a prescribed finite-energy ramp, and continuous-time uniform error. It is not an identification result for general metrics, arbitrary gauge or diffeomorphism classes, dynamical spacetimes, Kerr geometries, coupled sourced field equations, unknown charge, magnitude-only signals, arbitrary instrument mixtures, adaptive designs, finite time tags, or actual experiments. No external submission, release or acceptance is represented by this author revision.

\section{Removing the axial ruler: a two-species experiment}\label{axial}
The preceding sections are the unit-axial experiment of QCSR-E Rev1
\cite{qcsreone}. We now change the physical prior, not the data norm or the
causal inverse lemma. In this section and the following sections $Z$ denotes
the \emph{physical axial scale}, not the symbol $Z=N^2$ in
\eqref{coef}. In particular, theorems \ref{thmrank} and \ref{thmrisk}
retain their original unit-axial hypotheses.

Let
\begin{equation}\label{axmetric}
 g=N^2(-dt^2+dx^2)+R^2(d\phi-\Omega dt)^2+Z^2 dz^2,
 \qquad A=\Phi\,dt+\Psi\,d\phi .
\end{equation}
The optical coordinate, clock, periods, charge and gauge are calibrated as
in Section~\ref{physical}. The six real smooth fields
$(N,R,Z,\Omega,\Phi,\Psi)$ are $C^2$ with fixed jet caps, with $N,R,Z$
uniformly positive and bounded, and constant at $(1,R_0,1,0,0,0)$
on the fixed collars. Require $R|\Omega|<N$.
Two species have the same fixed known nonzero charge $q$ and known
mass-squared coefficients $\mu_0>0$ and
$\mu_1=\mu_0+\Delta$, $0<\Delta\le\Delta_0$, where $\Delta_0$ is fixed.
They share a single real continuous scalar $V$ with a fixed sup cap
and $\mu_0+V>0$ in each world. The scalar can differ between worlds;
no uniform continuity modulus or derivative bound is imposed.
For necessity and lower bounds, assume fixed nondegenerate $C^2$
product slack about the baseline for supported smooth perturbations
of all six fields, and a positive sup-norm slack for continuous supported
$V$ about zero, subject to positivity. These are independent fixed
neighborhoods; the lower pairs do not require slack that depends on
$\Delta$ or noise. All constructed scalars vanish on both collars.

A channel is a labeled triple $(\mu,m,l)$ with $\mu\in\{\mu_0,\mu_1\}$
and the same allowed Fourier frequencies as before. For each species
prescribe the sum of its selected modes with known nonzero amplitudes
times the ramp $f$ of Section~\ref{physical}. There is one prescribed
drive per species (not an independently varied mode-by-mode time
profile). The observed data are the normalized coherent complex
normal trace in each selected channel, on $[0,2L]$.
Use zero past, no incoming wave and transparent half-line continuation
at the outer collar; extend $V$ continuously and boundedly.

\subsection{Exact reduction and transfer of the causal estimate}
The determinant of the $(t,\phi)$ block is $-N^2R^2$, and hence
$\sqrt{|g|}=N^2RZ$. The inverse has nonzero components
\[
 g^{tt}=-N^{-2},\quad g^{t\phi}=-\Omega N^{-2},\quad
 g^{\phi\phi}=R^{-2}-\Omega^2N^{-2},\quad
 g^{xx}=N^{-2},\quad g^{zz}=Z^{-2}.
\]
Use the minimally coupled equation of Section~\ref{physical} with
mass coefficient $\mu$. Multiplication by $N^2$ gives
\begin{align*}
 0={}&-(D_t+\Omega D_\phi)^2 U+
 (RZ)^{-1}\partial_x(RZ\partial_x U)\\
 &+N^2R^{-2}D_\phi^2 U+N^2Z^{-2}\partial_z^2 U-N^2(\mu+V)U .
\end{align*}
Only tangential differentiation commutes with the spatial coefficients.
With $S=\sqrt{RZ}$, $S_0=\sqrt{R_0}$ and
$U=e^{i(m\phi+lz)}w(x,t)$, set $u=(S/S_0)w$.
The radial term transforms according to
\[
 (RZ)^{-1}(RZ w_x)_x=(S_0/S)(u_{xx}-(S''/S)u).
\]
Thus the full equation for the normalized mode is
\begin{align}
 u_{tt}-u_{xx}+2iB_m u_t+(Q_{\mu,m,l}-B_m^2)u&=0,\label{axpde}\\
 W=\Phi+\Omega\Psi,\qquad B_m&=m\Omega-qW,\label{axB}\\
 Q_{\mu,m,l}&=\frac{S''}{S}+N^2(\mu+V)
       +\frac{N^2}{R^2}(m-q\Psi)^2+\frac{N^2}{Z^2}l^2.\label{axQ}
\end{align}
No curvature term, mixed temporal square or electromagnetic contribution
is discarded. In particular $Q$ is real before the subtraction of $B_m^2$.
At the inner collar $N=1$, $S=S_0$, $S'=0$ and $A_x=0$.
The physical normal $N^{-1}D_x$, projected with known normalized
periodic measure and divided by the drive amplitude, therefore yields
$u_x(0,t)$; use the known sign if measuring the opposite normal.
The physical area is also known there. Consequently the same normalized
record $F(t)=u_x(0,t)+f'(t)$ as in \eqref{record} is measured,
with $u(0,t)=f(t)$ and the same right-hand convention.

For each fixed finite menu the reduced $B_m$ is real, collar-zero
and uniformly $C^2$-bounded, and $Q_{\mu,m,l}$ continuous and real with
a uniform sup cap. In fact $S$ is bounded away from zero with uniformly
bounded $C^2$ jets and $\mu\le\mu_0+\Delta_0$; no derivative of
$S''/S$ or $V$ is needed. Thus the entire proof in
Sections~\ref{kernel}--\ref{primitive}, including the rough-limit and
endpoint arguments, applies without modification.

For a contrast $dG=G_1-G_2$, abbreviate the real anchored primitives
$P_g(y)=\int_0^y g(x)\dd x$ and
$H_g(y)=\int_0^y(y-x)g(x)\dd x$.
Lemma~\ref{complexsplit} gives, in every channel,
\begin{equation}\label{axprimitive}
 c\big(\norm{P_{dB}}+\norm{H_{dQ}}\big)
 \le\norm{F_1-F_2}
 \le C\big(\norm{P_{dB}}+\norm{H_{dQ}}\big).
\end{equation}
Here the record norm is the complex-modulus sup on $[0,2L]$,
and primitive norms are on $[0,L]$.
The constants are independent of $0<\Delta\le\Delta_0$ and the worlds,
for fixed discrete menu and prior. To emphasize the analytic mechanism,
the inherited Wronskian \eqref{D1} uses
$d(Q-B^2)=dQ-(B_1+B_2)dB$, not merely $dQ$.
The two single tails and the product tail are controlled by
\eqref{angleIBP}--\eqref{bounds}, including the nonvanishing lower-axis
terms; the diagonal coefficients in \eqref{signed} are orthogonal after
rotation by a unit phase. These are exact bounds on \emph{signed}
primitives of full nonlinear coefficient contrasts. Causal support,
finite energy and uniqueness, continuity of $F$ and independence of the
continuation through $2L$ also follow from the same proof.
No impulse is driven and no derivative of noisy data is taken.

\section{Absolute scale ambiguity at one mass}\label{onealias}
For a single observed mass label $\mu$, let $a>0$ be a smooth scale
equal to one on both collars. Transform
\[
 (\widetilde N,\widetilde R,\widetilde Z)=a(N,R,Z),\qquad
 (\widetilde\Omega,\widetilde\Phi,\widetilde\Psi)=(\Omega,\Phi,\Psi).
\]
Then $\widetilde g=a^2g$, $\widetilde S=aS$, both metric ratios in
\eqref{axQ} and all $B_m$ are invariant, and $R|\Omega|<N$ is preserved.
Choose
\begin{equation}\label{axcomp}
 \mu+\widetilde V=
 \frac{S''/S+N^2(\mu+V)-(aS)''/(aS)}{a^2 N^2}.
\end{equation}
The derivative term includes the cross term
$(aS)''/(aS)-S''/S=a''/a+2(a'/a)(S'/S)$.
This is one scalar independent of both Fourier labels. Substitution in
\eqref{axQ} proves equality of reduced operators for \emph{all} modes,
including the temporal square.

Indeed equality holds for the entire single-species causal boundary map.
Write $\mathcal D_S v=S^{-2}(S^2v_x)_x$. Direct product
differentiation gives
\[
 \mathcal D_{aS}(U/a)=a^{-1}\mathcal D_S U-a^{-2}U\mathcal D_S a.
\]
All tangential terms commute with $a^{-1}$, and
$\mathcal D_S a/a=(aS)''/(aS)-S''/S$.
Equation \eqref{axcomp} thus intertwines the full physical equation
(after multiplication by the respective lapse square), with transformed
solution $\widetilde U=U/a$. Since $a=1$ in open collars, the field and
its physical normal are unchanged there, not just its modal normalization.
Extend $a=1$ outside and choose the same continuation. The transformation
preserves zero past and the exterior condition. For arbitrary admissible
causal boundary drives the map equality follows by this identity and
uniqueness; multiplication by a fixed positive smooth scale preserves
finite energy, and weak solutions and normal traces follow by density or
the weak form of the same identity. Interior fields need not agree;
independently calibrated interior sources or probes are not part of this
boundary-map assertion.

For a legal pair use the flat baseline, all potentials zero, and
$a=1+\epsilon b$ with fixed nonconstant $b\in C_c^\infty$ of the
free interval. Then
\[
 \widetilde V=(\mu-a''/a)/a^2-\mu.
\]
All smooth changes are $O(|\epsilon|)$ in $C^2$, the scalar is supported
and $O(|\epsilon|)$ in sup uniformly in the allowed mass range.
Choose small nonzero $\epsilon$ by product slack so that
$\mu_0+\widetilde V\ge\mu_0/2$ (also when the observed mass is
$\mu_1$). The argument for genuinely curved geometry is given below.
If instead compensation is fixed at $\mu_0$, the second species has
the exact residual
\begin{equation}\label{gapresidual}
 \widetilde Q_{\mu_1,m,l}-Q_{\mu_1,m,l}=\Delta N^2(a^2-1),\qquad
 \widetilde B_m-B_m=0 .
\end{equation}
Thus a nontrivial common rescaling cannot preserve both species in
all sectors at a positive gap. Independent material scalars for the two
species would defeat this mechanism.

\section{Five-column completeness and physical necessity}\label{axrank}
Use real coefficient fields
\begin{equation}\label{axcoef}
 \begin{aligned}
 A_*&=N^2, & T&=N^2/R^2, & U_*&=N^2/Z^2,\\
 J&=-2qT\Psi, & C&=S''/S+A_* V+q^2T\Psi^2,& C_0&=C+\mu_0 A_* .
 \end{aligned}
\end{equation}
Only $C,C_0$ can be rough; the positive ratios and $A_*$ have uniform
positive lower bounds and $C^2$ caps, as does $J$ for its jets.
The full polynomial design is
\begin{equation}\label{axdesign}
 Q_{\mu,m,l}=C+mJ+m^2T+l^2U_*+\mu A_*
 = C_0+mJ+m^2T+l^2U_*+e\Delta A_* ,
\end{equation}
where $e=(\mu-\mu_0)/\Delta\in\{0,1\}$.

\begin{theorem}[Unknown axial scale: exact minimal design]\label{axrankthm}
At every positive gap, under the stated nondegenerate prior, a fixed finite
menu identifies all seven physical fields if and only if the real matrix
$M$ with rows $(1,m,m^2,l^2,\mu)$ has rank five. A deficient menu admits
two admissible worlds, one flat and one nonflat, whose reduced operators
in every selected channel agree identically. In particular, complete
joint geometry recovery requires at least five labeled channels; five
suffice. Rank deficiency need not make every individual field ambiguous.
\end{theorem}
\begin{proof}
At exact data equality, \eqref{axprimitive} implies $dB=dQ=0$ by
exact differentiation of the anchored primitives. If $M$ has rank five,
a real left inverse gives $C,J,T,U_*,A_*$. Full rank requires at least
three angular indices (otherwise the first three columns are dependent)
and both mass labels. Two distinct $m$ determine $\Omega,W$ from
\eqref{axB}. Invert by
\begin{equation}\label{axinverse}
 \begin{aligned}
 N&=\sqrt{A_*}, & R&=\sqrt{A_*/T}, & Z&=\sqrt{A_*/U_*},\\
 \Psi&=-J/(2qT), & \Phi&=W-\Omega\Psi,\\
 V&=\frac{C-S''/S-q^2T\Psi^2}{A_*}
   =\frac{C_0-S''/S-q^2T\Psi^2}{A_*}-\mu_0 .
 \end{aligned}
\end{equation}
The exact recovered $C^2$ function $S$ determines its own second
derivative on the closed interval (one-sided at the endpoints);
there is no noisy stability assertion for that derivative.

For necessity let $d=(d_C,d_J,d_T,d_U,d_A)$ be a nonzero real
null vector of $M$. If at least two distinct angular values occur,
any such vector has $(d_T,d_U,d_A)\ne(0,0,0)$:
otherwise $d_C+md_J=0$ at two distinct $m$ forces both remaining
entries zero. If all modes of a nonempty menu have one angular value $m_0$,
choose $d=(-m_0^2,0,1,0,0)$; for the empty menu take $d_A=1$
and all other entries zero. These cases exhaust deficient menus.
Starting at
$(C,J,T,U_*,A_*)=(0,0,R_0^{-2},1,1)$, prescribe the tuple
perturbed by $\epsilon b(x)d$, where $b$ is a fixed nonzero smooth
compact interior bump. Lift by \eqref{axinverse}, setting
$\Omega=\Phi=0$ (so $W=0$).
For sufficiently small nonzero $\epsilon$ the three positive
coefficients remain bounded away from zero and the smooth physical
fields differ from the baseline by $O(|\epsilon|)$ in $C^2$.
In particular the true curvature $S''/S=O(|\epsilon|)$,
and the single recovered scalar is supported and $O(|\epsilon|)$
in sup, giving $\mu_0+V\ge\mu_0/2$. All caps, collars and the
shift inequality hold by slack. The operator difference (perturbed
minus baseline) is
\[
 dB_m=0,\qquad
 dQ_{\mu,m,l}=\epsilon b(x)(d_C+md_J+m^2d_T+l^2d_U+\mu d_A)=0
\]
for each selected triple. Thus arbitrary causal drives in these
sectors give equal records; the collar and continuation are identical.
The size of the lift may depend on the fixed menu, and the entire true
curvature is compensated by one shared scalar rather than by per-mode
or per-species material adjustments.

At least one of $N,R,Z$ varies, since unchanged scales would imply
unchanged $A_*,T,U_*$. To verify genuine geometric change, put
$\xi=\int_0^x N(r)\dd r$ in the zero-shift metric. Its diagonal
warped form is
\[
 \dd\xi^2-N(\xi)^2dt^2+R(\xi)^2d\phi^2+Z(\xi)^2dz^2 .
\]
For fiber $i$ with scale $f_i=N,R,Z$ and sign
$\varepsilon_i=-1,+1,+1$, respectively, the Christoffels
$\Gamma^\xi_{ii}=-\varepsilon_i f_i f_{i,\xi}$ and
$\Gamma^i_{\xi i}=f_{i,\xi}/f_i$ imply the radial component
$\mathcal R_{\xi i\xi i}=-\varepsilon_i f_i f_{i,\xi\xi}$
in the usual curvature convention. A flat metric would force
each scale affine in $\xi$ and hence constant by the collar.
At least one scale varies: the perturbed metric is nonflat somewhere,
unlike the baseline. This also proves geometric inequivalence of the
common-scale pair in Section~\ref{onealias}.
\end{proof}

The canonical five triples
$(\mu_0,0,0),(\mu_0,k,0),(\mu_0,-k,0),
(\mu_0,0,l_1),(\mu_1,0,0)$ have $k,l_1\ne0$ allowed.
Centering the mass column, their determinant in order
$(C_0,J,T,U_*,A_*)$ is $2k^3l_1^2\Delta$, from the matrix
\[
 \begin{pmatrix}
 1&0&0&0&0\\
 1&k&k^2&0&0\\
 1&-k&k^2&0&0\\
 1&0&0&l_1^2&0\\
 1&0&0&0&\Delta
 \end{pmatrix}.
\]
Label the corresponding $Q$'s $Q_0,Q_+,Q_-,Q_l,Q_1$.
Then
\begin{align*}
 C_0&=Q_0,& J&=(Q_+-Q_-)/(2k),\\
 T&=(Q_++Q_--2Q_0)/(2k^2),&
 U_*&=(Q_l-Q_0)/l_1^2,\\
 A_*&=(Q_1-Q_0)/\Delta,&
 \Omega&=(B_k-B_{-k})/(2k),\qquad W=-B_0/q .
\end{align*}
Opposite axial signs yield the same column values; distinct labels
alone do not guarantee rank. For example if $l$ is either zero or
$l_1$ and the two species are assigned according to
$e=l^2/l_1^2$, the mass column is dependent even with both species
and three distinct angular values. No genericity assumption on
frequencies is needed.

\section{Sharp uniform scale precision at positive gap}\label{axrisk}
Use deterministic error at most $\delta$ in each real and imaginary
component in sup on $[0,2L]$. The observer knows the gap and the
labels. Let $\mathcal R_G(\delta,\Delta)$ be the separate minimax
sup risk as in Section~\ref{statements}, for $G=N,R,Z$; define
$\mathcal R_{\rm joint}$ by the maximum of the three errors.
The discrete menu $(e,m,l)$ is fixed as the gap varies.

\begin{theorem}[Joint gap/noise law for the three absolute scales]\label{axriskthm}
For each fixed complete index menu (in particular the five-channel
design above), for each $G=N,R,Z$ and the joint maximum loss,
there are $0<c\le C<\infty$ independent of $\delta\ge0$ and
$0<\Delta\le\Delta_0$ such that
\begin{equation}\label{axrate}
 c\min\{1,\sqrt{\delta/\Delta}\}
 \le \mathcal R_G(\delta,\Delta)
 \le C\min\{1,\sqrt{\delta/\Delta}\}.
\end{equation}
The upper bound needs no perturbation slack; the lower uses the fixed
slack above. Constants can depend on the prior, collars, fixed
calibration, charge, mass range and index-menu conditioning, but not
on noise or gap. The lower pair applies to any fixed finite menu.
Exact risk is zero at every positive gap for a complete menu.
At zero gap the one-mass ambiguity gives positive noiseless risk under
slack, rather than an interpretation of \eqref{axrate} at division by zero.
\end{theorem}

\subsection{Upper bound: cancel material before interpolation}
Two worlds compatible with the same observation have complex-modulus
distance at most $2\sqrt2\delta$ in each channel, so
\eqref{axprimitive} bounds $H_{dQ}$ and $P_{dB}$ by $C\delta$.
Define the gap-independent matrix $D$ with rows $(1,m,m^2,l^2,e)$;
$M=D F_\Delta$ where $F_\Delta$ equals the identity except for its
$(1,5)$ entry $\mu_0$ and $(5,5)$ entry $\Delta$.
Thus rank is independent of positive gap. Invert $D$ once by a fixed
left inverse, not an inverse whose untracked constants depend on gap.
Since the contrast primitive is linear, \eqref{axdesign} yields
\begin{equation}\label{axupperprim}
 \norm{H_{dC_0}}+\norm{H_{dJ}}+\norm{H_{dT}}+
 \norm{H_{dU_*}}+\Delta\norm{H_{dA_*}}\le C_1\delta .
\end{equation}
In the canonical design, $H_{dA_*}=(H_{dQ_1}-H_{dQ_0})/\Delta$,
and $T,U_*$ use same-species differences, as displayed above.
This cancels the common rough $C_0$, including the full Liouville
curvature, weighted scalar and magnetic square. It subtracts signed
\emph{coefficient primitives}, not raw measured traces governed by
different nonlinear kernels. No derivative of $C_0$ is bounded.

For completeness, let $g$ be any real $C^2$ contrast of $A_*,T,U_*$
vanishing on the collars, and $H=H_g$. At a free point $x$ choose
$h$ smaller than a fixed $h_c>0$ and both collar widths, so the interval
of averaging lies in $[0,L]$. The centered second difference of $H$
divided by $h^2$ is
\[
 h^{-2}\int_{-h}^{h}(h-|v|)g(x+v)\dd v .
\]
The triangular kernel has total mass one, odd moment zero and
second moment $h^2/6$. Taylor's remainder therefore gives
\begin{equation}\label{axinterp}
 |g(x)|\le 4\norm H/h^2+\norm{g''}h^2/12 .
\end{equation}
On the collars $g=0$. For $\norm H\le C\eta$ and small positive
$\eta$, take $h$ proportional to $\eta^{1/4}$; for larger $\eta$
use fixed sup caps, and for $\eta=0$ use exact differentiation.
Consequently \eqref{axupperprim} implies
\begin{align*}
 \norm{dA_*}&\le C_2\min(1,\sqrt{\delta/\Delta}),\\
 \norm{dT}+\norm{dU_*}&\le C_2\min(1,\sqrt\delta).
\end{align*}
The latter bound is at most a fixed multiple of the former scale since
$\Delta\le\Delta_0$. The inverse map $(A_*,T,U_*)\mapsto(N,R,Z)$
is uniformly Lipschitz on the fixed bounded positive-denominator box
of admissible coefficients. The compatibility diameters of all three
scales therefore obey the upper law. Selecting any compatible admissible
world (arbitrary output only for infeasible observations) attains this
diameter bound jointly, because the true world is compatible. This is an
abstract deterministic estimator, not a numerical inversion of noisy
derivatives, a compactness claim or a stochastic measurability claim.
The estimates for $T,U_*$ also show that the ratios $N/R,N/Z,R/Z$
have upper moduli $O(\min(1,\sqrt\delta))$ without the mass-gap penalty;
no sharp lower assertion for ratios is needed here.

\subsection{Matching nonlinear lower pair with compact signed moments}
Fix $x_*$ in the free interval, $0<h\le h_0\le1$ so that
$[x_*-h_0,x_*+h_0]$ lies strictly inside it, and a nonzero real
$\psi\in C_c^\infty(-1,1)$. For fixed small $\gamma>0$ set
\[
 v_h=\gamma h^2\psi''((x-x_*)/h),\qquad a_h=\sqrt{1+v_h}.
\]
Compare the flat baseline with the common-scale geometry
$(N,R,Z)=(a_h,R_0a_h,a_h)$, $\Omega=\Phi=\Psi=0$, and
\begin{equation}\label{axhard}
 V_h=(\mu_0-a_h''/a_h)/a_h^2-\mu_0 .
\end{equation}
The uniform estimates are $\norm{v_h}=O(\gamma h^2)$,
$\norm{v_h'}=O(\gamma h)$, $\norm{v_h''}=O(\gamma)$.
With $\gamma$ small, $1+v_h\in[1/2,3/2]$, and the exact curvature is
\[
 \frac{a_h''}{a_h}=
 \frac{v_h''}{2(1+v_h)}-\frac{(v_h')^2}{4(1+v_h)^2}.
\]
In particular all three scale changes have $C^2$ jets $O(\gamma)$
and $\norm{V_h}=O(\gamma)$ uniformly. Choose $\gamma$ once to fit
the fixed slack and maintain $\mu_0+V_h\ge\mu_0/2$.
The supported scalar is smooth for each $h$, but its derivatives
need not be uniformly bounded; no such cap was assumed. Both species in
the perturbed world use exactly this scalar, retaining the full curvature
including the quadratic derivative term.

Equation \eqref{axcomp} annihilates every $\mu_0$ contrast; by
\eqref{gapresidual} all $\mu_1$ contrasts are exactly $\Delta v_h$,
independent of $m,l$, with all $B$ contrasts zero.
Compact support gives the two signed moment identities
\[
 \int_0^L v_h(x)\dd x=\int_0^L x v_h(x)\dd x=0,qquad
 H_{\Delta v_h}(y)=\Delta\gamma h^4\psi((y-x_*)/h).
\]
The latter has second derivative $\Delta v_h$ and zero value and
first derivative at zero; in particular no affine tail survives
outside the support. Its sup is a fixed positive multiple of
$\Delta h^4$. Also $a_h-1=v_h/(a_h+1)$ gives separations
$\Theta(h^2)$ in $N,Z$ and $R_0$ times this in $R$.
The nonzero compact profile has $\psi''\not\equiv0$.

The upper half of \eqref{axprimitive} bounds the max complex
distance of every selected record by $K\Delta h^4$ with fixed
$K>0$ independent of gap and $h$. It vanishes exactly for species
zero; in a species-one channel the other half gives matching order.
For $\delta>0$ choose
\[
 h=\min\{h_0,(2\delta/(K\Delta))^{1/4}\}.
\]
The componentwise midpoint of the two record vectors is then
compatible with both worlds (complex distance at most $2\delta$
implies each real midpoint error is at most $\delta$).
The triangle inequality forces at least half the physical separation
as error in at least one world, for each individual field and hence
for the joint loss. As $h^2=\min\{h_0^2,\sqrt{2\delta/(K\Delta)}\}$,
this is the lower bound of \eqref{axrate}, including saturation.
At $\delta=0$ the lower inequality is trivial and exact uniqueness
gives zero risk. Uniform consistency in arbitrary joint positive-gap
paths thus holds exactly when $\delta/\Delta\to0$.
At $\Delta=0$ a fixed interior conformal bump gives exact equality
with positive separation in each scale, even for the full boundary
map. Extra fixed modes cannot improve the uniform exponent; the
constants are not claimed uniform for unbounded frequencies or
growing/adaptive menus.

\section{Relation of the two experiments and prior work}\label{axscope}
In the original unit-axial experiment the $l^2$ column is an absolute
ruler for $N^2$ and the conformal change of Section~\ref{onealias}
would violate that prior. Removing the ruler replaces the axial weight
by $N^2/Z^2$ and the radial weight by $RZ$. The additional mass-squared
column supplies the absolute ruler, provided it is independent.
The unit-axial separate rates of Theorem~\ref{thmrisk}, including
the slower true temporal-potential rate and the noisy scalar obstruction,
are retained exactly for that experiment. The new sharp uniform theorem
concerns the absolute scales $N,R,Z$, not a blanket extension of
all the other-field minimax laws to the two-species model.

Liimatainen and Oksanen \cite{liimatainen2022}, Proposition 2.1 and
Theorems 1.1--1.2, give a conformal transformation identity for
the scalar wave operator and time-dependent nonisometric metrics
with identical restricted boundary data. In four spacetime dimensions
their scale acts by reciprocal multiplication of the field, producing
a zeroth-order error involving the wave operator on the scale.
Their pure-wave invariance uses wave-harmonic scales; our stationary
radial scale instead pays this error with an admissible material
coefficient, as verified directly for a charged minimally coupled field.
A compact stationary scale in the flat baseline cannot be nonconstant
and wave-harmonic. Our single-species whole causal boundary-map
ambiguity in this ansatz and its breaking by a shared scalar at two
masses are different contracts, not a claim of new general conformal
covariance or of exhaustive literature priority.

QCSR-B Rev5 \cite{qcsrb}, Section 2 and Theorem 1, already proves
the same saturating $\sqrt{\delta/\Delta}$ continuous law for a
radial conformal factor in a static spherical conformally Minkowski
geometry. That work uses real s-waves, conformal curvature coupling
and a $C^2$ shared scalar; the reduced potential is
$b(\mu_j+V)$ with $b$ the squared conformal factor, and the gap
difference is $\Delta b$. Its Lemma 2 controls a real signed double
primitive. The new result does not claim that gap law as newly
discovered. It extends the ruler mechanism to three independent
stationary cylindrical scales, minimally coupled charged complex waves,
true radial curvature and rough common scalar, with an exact necessary
and sufficient five-column criterion. The finite-tag, statistical,
adaptive and finite-exposure results of QCSR-B are not imported.
The actual Rev1 source and the first five pages of the actual B Rev5
PDF were consulted; the primary published work and preprint above
were checked. This comparison is focused rather than exhaustive.

The E02 R01 analytic record and independent R02 scoped PASS were
authenticated from the supplied author bundle, and the original
diagnostics accompany this revision unchanged. The proofs above use
the genuine Rev1 causal input and its signed separation proof, not
a reconstructed kernel. The scripts are exact algebra diagnostics,
not PDE simulations or numerical evidence for universal inequalities.
The README and Closure distinguish newly replayed checks from
earlier archive-dependent audit claims.

Both experiments use fixed calibrated stationary cylindrical priors,
known nonzero charge, continuous labeled coherent complex normal
records and known boundary ramps. The extension uses exactly two known
species and a within-world shared scalar. Neither experiment establishes
a result for general or dynamical metrics, arbitrary gauge or coordinate
equivalence, coupled sourced field equations, unknown charge/phase,
arbitrary instrument mixtures, interior probes, finite time tags,
statistical or adaptive sampling, or actual hardware. Lower bounds
depend on the stated nondegenerate perturbation and scalar slack;
different priors require separate analysis. No external submission,
release or acceptance is represented by this author revision.

\section{Equal-mass curvature contrast as an absolute ruler}\label{curruler}

The preceding two-mass experiment distinguishes absolute geometry from
material by changing the coefficient of the mass term. Here we ask
whether a different known geometric response can do so at \emph{equal}
mass, with a smaller penalty as the response gap closes. We retain
the physical cylinder \eqref{axmetric}, calibration, rough shared
scalar and coherent continuous ramp observation, but change the known
probe label from mass to signed scalar-curvature coupling.

\subsection{Physical contract and statement}\label{curcontract}

Let $x\in[0,L]$ be the calibrated optical coordinate, $t$ the calibrated
clock, $\phi$ of period $2\pi$ and $z$ of period $Z_{\rm per}$.
As in Section~\ref{axial}, the six real fields
$(N,R,Z,\Omega,\Phi,\Psi)$ have fixed uniform $C^2$ jet caps;
$N,R,Z$ have fixed positive lower and finite upper bounds and
$R|\Omega|<N$. The two fixed positive-width collars have
$(N,R,Z,\Omega,\Phi,\Psi)=(1,R_0,1,0,0,0)$ for known $R_0>0$,
not necessarily one. The free interval has nonempty interior.
Here $Z$ is the physical axial scale, as in \eqref{axmetric}, not
the symbol in \eqref{coef}. The electromagnetic one-form is
$A=\Phi\,dt+\Psi\,d\phi$, with calibrated gauge $A_x=A_z=0$.
The geometry and electromagnetic coefficients are external, not
subject to coupled field equations.

Both prescribed probes have the same known mass-squared coefficient
$\mu>0$ and fixed known charge $q\ne0$. Their signed curvature
couplings are $\xi_0$ and $\xi_1=\xi_0+\Delta_\xi$, with
$0<\Delta_\xi\le d_0$ and both couplings in fixed bounded ranges.
The scalar $V$ is real continuous with a fixed sup cap and $\mu+V>0$.
There is one shared $V$ for the two probes and every mode in each
world; $V$ may differ between worlds. No uniform derivative cap or
continuity modulus is imposed on $V$. For all lower statements we
assume the fixed nondegenerate $C^2$ product slack for smooth supported
perturbations of the six fields about the flat collar baseline and
independent positive sup-norm slack for supported continuous $V$
about zero, subject to positivity. All lower constructions have
zero scalar on the collars. The upper statements use only the caps.

With $D_\alpha=\partial_\alpha-iqA_\alpha$, the actual wave equation is
\begin{equation}\label{curkg}
 \bigl[\square_{g,A}-\mu-V-\xi_j\operatorname{Scal}(g)\bigr]
 \mathcal U_j=0,\qquad
 \square_{g,A}\mathcal U=|g|^{-1/2}D_\alpha
    (|g|^{1/2}g^{\alpha\beta}D_\beta\mathcal U).
\end{equation}
Our sign convention is
$R^a{}_{bcd}=\partial_c\Gamma^a_{db}-\partial_d\Gamma^a_{cb}
+\Gamma^a_{ce}\Gamma^e_{db}-\Gamma^a_{de}\Gamma^e_{cb}$,
$\operatorname{Ric}_{bd}=R^a{}_{bad}$. No positivity of the total
curvature-modified mass is needed for the causal comparison.
These probes are mathematical stipulations, not a claim of available
species or of controllable curvature couplings.

The five labeled channels, in order, are
\begin{equation}\label{curmenu}
 (\xi_0,0,0),\quad(\xi_0,k,0),\quad(\xi_0,-k,0),\quad
 (\xi_0,0,l_1),\quad(\xi_1,0,0),
\end{equation}
where $k\in\mathbb Z\setminus\{0\}$ and
$l_1\in(2\pi/Z_{\rm per})\mathbb Z\setminus\{0\}$.
Per probe use one prescribed superposition of its selected modes with
known nonzero amplitudes times the same ramp $f$ of
Section~\ref{physical}: zero for negative time, $f(t)=t$ through $2L$,
then a fixed finite-energy taper. Use zero past, no incoming wave and
transparent half-line continuation. The data are the five normalized
coherent complex physical normal records on the entire $[0,2L]$,
with separate deterministic sup error at most $\delta$ in each real
and imaginary component. The convention for the known front is
\eqref{record}; it does not affect differences. No independent
time-profile variation per mode is required.

For $G=N,R,Z$ use the separate deterministic minimax risk of
Section~\ref{statements}, now over this two-probe prior. Write
$\mathcal R_{\rm joint}$ for the same infimum over estimators and
supremum over worlds and errors with loss
$\max_{G=N,R,Z}\norm{\widehat G-G}$ on $[0,L]$.

\begin{theorem}[Equal-mass curvature ruler]\label{curriskthm}
For the canonical menu \eqref{curmenu} every positive coupling gap
gives exact identification of all seven physical fields
$(N,R,Z,\Omega,\Phi,\Psi,V)$. For each
$G\in\{N,R,Z,\mathrm{joint}\}$, under the stated slack for lower bounds,
there are fixed $0<c\le C<\infty$ such that for every $\delta\ge0$ and
$0<\Delta_\xi\le d_0$,
\begin{equation}\label{currate}
 c\min\{1,\max(\sqrt\delta,\delta/\Delta_\xi)\}
 \le \mathcal R_G(\delta,\Delta_\xi)
 \le C\min\{1,\max(\sqrt\delta,\delta/\Delta_\xi)\}.
\end{equation}
The constants are independent of noise, gap and couplings within
their fixed bounded ranges. At zero gap an exact whole causal
boundary-map alias yields a positive noiseless lower risk for
each absolute scale and jointly. The positive-gap formula is
not evaluated at zero gap.
\end{theorem}

\subsection{Charged reduction and Lorentzian curvature}\label{curreduction}

The determinant is $-N^4R^2Z^2$, and the inverse entries are
$g^{tt}=-N^{-2}$, $g^{t\phi}=-\Omega N^{-2}$,
$g^{\phi\phi}=R^{-2}-\Omega^2N^{-2}$,
$g^{xx}=N^{-2}$, $g^{zz}=Z^{-2}$.
Define
\[
 S=\sqrt{RZ},\quad S_0=\sqrt{R_0},\quad
 T=N^2/R^2,\quad K=N^2/Z^2,\quad
 \mathcal C=N^2\operatorname{Scal}(g),\quad W=\Phi+\Omega\Psi .
\]
Multiplication of \eqref{curkg} by $N^2$ yields
\begin{align}
 0={}&-(D_t+\Omega D_\phi)^2\mathcal U_j
  +(RZ)^{-1}\partial_x(RZ\partial_x\mathcal U_j)\notag\\
 &+T D_\phi^2\mathcal U_j+K\partial_z^2\mathcal U_j
 -[N^2(\mu+V)+\xi_j\mathcal C]\mathcal U_j .\label{curphysicalpde}
\end{align}
Only tangential derivatives commute with spatial coefficients.
For the normalized harmonic
$\mathcal U_j=e^{i(m\phi+lz)}(S_0/S)u$, the radial divergence
becomes $(S_0/S)(u_{xx}-(S''/S)u)$ times the harmonic.
The temporal operator is $\partial_t+iB_m$ and the angular
operator acts by $i(m-q\Psi)$. Thus exactly
\begin{align}
 u_{tt}-u_{xx}+2iB_m u_t+(Q_{j,m,l}-B_m^2)u&=0,\label{curpde}\\
 B_m&=m\Omega-qW,\notag\\
 Q_{j,m,l}&=S''/S+N^2(\mu+V)+\xi_j\mathcal C
         +T(m-q\Psi)^2+Kl^2 .\label{curQ}
\end{align}
In particular the signed curvature response is weighted by $N^2$;
the temporal square and true Liouville curvature are retained.
At the inner collar $S=S_0$, $S'=0$, $N=1$, $A_x=0$.
Projection of the physical positive-$x$ unit normal $N^{-1}D_x$
against the known Fourier harmonic, with known periodic measure
and division by the nonzero drive amplitude, therefore yields
$u_x(0,t)$. The calibrated area supplies no unknown factor.
The outward sign, if used, is corrected as before. The record is
$F_{j,m,l}(t)=u_x(0,t)+f'(t)$, with the right convention at zero.

We compute $\mathcal C$ with the Lorentzian mixed-slice trace.
Set
\begin{gather*}
 n=\log N,\quad r=R/N,\quad \zeta=Z/N,\quad
 a=\log r,\quad b=\log\zeta,\\
 U=a+b,\quad D=a-b,\quad w=n+U/3 .
\end{gather*}
The symbols $U,D$ in this curvature computation are real spatial
log-ratio variables, not the physical wave or gauge derivative.
Write $\bar g=N^{-2}g=dx^2+H_{ij}(x)dy^i dy^j$ with
$y=(t,\phi,z)$ and
$H=-dt^2+r^2(d\phi-\Omega dt)^2+\zeta^2 dz^2$.
The slices are intrinsically flat because their metric coefficients
are constant along each slice. For $M=H^{-1}H'/2$, the radial
Christoffel blocks are $\Gamma^x_{ij}=-H'_{ij}/2$ and
$\Gamma^i_{xj}=M^i{}_j$, with the symmetric lower-index counterparts.
Indeed, setting $K_s=H'/2$, one obtains
\[
 \operatorname{Ric}_{xx}=-(\operatorname{tr}M)'
     -\operatorname{tr}(M^2),\qquad
 \operatorname{Ric}_{ij}=-(K_s)'_{ij}
      -(\operatorname{tr}M)(K_s)_{ij}+2(K_sM)_{ij}.
\]
Since $(H^{-1})'=-2MH^{-1}$, the tangential trace of the latter is
$-(\operatorname{tr}M)'-(\operatorname{tr}M)^2$. Hence
\[
 \operatorname{Scal}(\bar g)=-2(\operatorname{tr}M)'
       -(\operatorname{tr}M)^2-\operatorname{tr}(M^2).
\]
At each fixed $x$, in the coframe
$(dt,r(d\phi-\Omega dt),\zeta dz)$ the covariant tensor $H'/2$
has matrix
\[
 \begin{pmatrix}
 0&-r\Omega'/2&0\\
 -r\Omega'/2&a'&0\\
 0&0&b'
 \end{pmatrix}.
\]
Raising the first index by $\operatorname{diag}(-1,1,1)$ gives
opposite off-diagonal signs. Thus $\operatorname{tr} M=U'$,
$\operatorname{tr}(M^2)=a'^2+b'^2-r^2(\Omega')^2/2$,
a mixed trace, not a Euclidean Frobenius square. It follows that
\[
 \operatorname{Scal}(\bar g)=-2U''-\tfrac32(U')^2
        -\tfrac12(D')^2+\tfrac12 r^2(\Omega')^2 .
\]
In four dimensions the scalar conformal transformation
(also obtained by tracing the Schouten transformation in
\cite[Sec.~2.2, Eq.~(6)]{currygover2014}) gives
\[
 \mathcal C=\operatorname{Scal}(\bar g)-6\bar\square n
               -6|dn|_{\bar g}^2,\quad
 \bar\square n=n''+U'n',\quad |dn|_{\bar g}^2=(n')^2.
\]
With $n=w-U/3$ the $U''$ terms cancel, leaving the exact identity
\begin{equation}\label{curidentity}
 \boxed{\mathcal C=-6w''-6(w')^2-2U'w'
   -\tfrac16(U')^2-\tfrac12(D')^2+\tfrac12 r^2(\Omega')^2.}
\end{equation}
For fixed ratios and zero shift it reduces to $-6N''/N$;
for constant lapse and ratios but varying shift the curvature is
$+r^2(\Omega')^2/2$. The collar values are
$U=D=\log R_0$, $w=(\log R_0)/3$ and all first derivatives zero.
The flat cylinder here has constant radius $R_0$, not polar radius
$x$. Positive scales and the physical $C^2$ caps imply fixed $C^2$
caps for the log variables and ratios. In particular
$\mathcal C$ is uniformly bounded continuous, not assumed to have
any bounded derivative.

\subsection{Exact shared-material cancellation and uniqueness}

For a two-world contrast write $dG=G_1-G_2$ (not the coupling gap)
and introduce signed anchored primitives for any contrast $g$:
\[
 Pg(y)=\int_0^y g(x)\dd x,\qquad
 Hg(y)=\int_0^y(y-x)g(x)\dd x .
\]
By Lemma~\ref{complexsplit}, applied to \eqref{curpde}, there are
uniform positive constants such that
\begin{equation}\label{curprimitive}
 c_0(\norm{P dB}+\norm{H dQ})\le
 \norm{F_1-F_2}\le C_0(\norm{P dB}+\norm{H dQ}).
\end{equation}
The coefficient norms are on $[0,L]$ and the data norm uses the
complex modulus on $[0,2L]$. This is the \emph{same} rough
single-channel theorem \eqref{equiv}--\eqref{signed}, not a
linearized inverse assertion. For completeness, the use of it here
is justified by the real collar-zero $C^2$ cap of $B_m$ and the real
continuous sup cap of $Q$, including $S''/S$, $V$ and
$\xi_j\mathcal C$. Both $\xi_j$ lie in fixed bounded ranges.
The derivative bounds of the inherited averaged two single tails
and product tail use no common continuity modulus or derivative
of $Q$, retaining the moving lower-axis contributions. The signed
Wronskian uses the full difference $d(Q-B^2)$; its diagonal terms
are $-2i C_0(y)P dB$ and $-2 C_0(y)H dQ$, where the phase
$C_0(y)$ in \eqref{signed} has unit modulus (unrelated to the
constant in \eqref{curprimitive}). Orthogonality of these signed
real primitives and Gronwall yield the lower comparison.
Thus all constants in \eqref{curprimitive} are gap-uniform.
Its causal construction likewise gives independence of bounded
continuous exterior extension through $2L$, finite energy and
uniqueness. Neither positivity of $Q$ nor differentiation of a
measured trace is used.

Introduce
\[
 J=-2qT\Psi,\qquad
 C_*=S''/S+N^2(\mu+V)+q^2T\Psi^2+\xi_0\mathcal C .
\]
For $j\in\{0,1\}$,
$Q_{j,m,l}=C_*+mJ+m^2T+l^2K+j\Delta_\xi\mathcal C$.
Writing $Q_0,Q_+,Q_-,Q_l,Q_1$ in the order \eqref{curmenu},
the exact signed combinations are
\begin{align}
 J&=(Q_+-Q_-)/(2k),&
 T&=(Q_++Q_--2Q_0)/(2k^2),\notag\\
 K&=(Q_l-Q_0)/l_1^2,&
 \Delta_\xi\mathcal C&=Q_1-Q_0,\label{curdesign}\\
 C_*&=Q_0,&
 \Omega&=(B_k-B_{-k})/(2k),\notag\\
 W&=-B_0/q.&&\notag
\end{align}
The algebraic determinant with columns $(C_*,J,T,K,\mathcal C)$
is $2k^3l_1^2\Delta_\xi$. Because $\mathcal C$ is constrained
by the geometry, this calculation is not a necessity theorem
for arbitrary curvature menus.

At equality of exact data \eqref{curprimitive} yields equality
of the primitives and hence (by exact differentiation) of the
continuous reduced coefficients. Recover $r=T^{-1/2}$,
$\zeta=K^{-1/2}$, and thus $U,D,\Omega,\mathcal C$.
Equation \eqref{curidentity} is a second-order scalar ODE for $w$,
with the fixed inner conditions $w(0)=(\log R_0)/3$, $w'(0)=0$.
Written as a first-order system its right side is continuous in
$x$ and locally Lipschitz in the dependent variables.
Uniqueness on the common interval of admissible solutions follows.
Existence on $[0,L]$ for admissible exact data follows from the
true world, not from a claim about arbitrary inconsistent data.
Then
\begin{equation}\label{curinverse}
 N=e^{w-U/3},\quad R=Nr,\quad Z=N\zeta,\quad
 \Psi=-J/(2qT),\quad\Phi=W-\Omega\Psi ,
\end{equation}
and
$V=(C_*-S''/S-q^2T\Psi^2-\xi_0\mathcal C)/N^2-\mu$.
This last step uses second derivatives of the \emph{exact}
recovered scales, and gives no uniform noisy scalar estimate.

\subsection{Gap-uniform upper modulus by anchored integration}

Two worlds compatible with the same noisy vector have complex
distance at most $2\sqrt2\delta$ in every channel. Applying
\eqref{curprimitive} first and then \eqref{curdesign} gives
\begin{equation}\label{curupperprim}
 \norm{H dT}+\norm{H dK}+\norm{H dJ}+\norm{H dC_*}
 +\Delta_\xi\norm{H d\mathcal C}+\norm{P d\Omega}
 \le C\delta .
\end{equation}
In particular $H d\mathcal C=(H dQ_1-H dQ_0)/\Delta_\xi$
cancels the rough shared ordinary material, the mass term and the
Liouville curvature before any interpolation. These are differences
of signed coefficient primitives, not differences of raw traces
across nonlinear kernels.

For a real $C^2$ contrast $g=dT,dK$, the centered second difference
of $Hg$ divided by $h^2$ is the triangular average of $g$.
Its Taylor remainder is at most $\norm{g''}h^2/12$, whence
\[
 |g(x)|\le 4\norm{Hg}/h^2+\norm{g''}h^2/12 .
\]
On free points a common positive upper step size is allowed by
the fixed collars, where the contrasts vanish. For small
$\delta>0$ choose $h$ proportional to $\delta^{1/4}$.
Similarly the first centered difference of $P d\Omega$ with
Lipschitz remainder at most $\norm{(d\Omega)'}h/2$
and $h$ proportional to $\sqrt\delta$ bounds $d\Omega$.
(Using the $C^2$ cap gives the stronger but unnecessary
$O(\delta^{2/3})$.) Smooth functions of the fixed positive ratio
box, with caps for large noise and exact equality at zero, give
\begin{equation}\label{curE}
 E:=\norm{dr}+\norm{d\zeta}+\norm{dU}+\norm{dD}
        +\norm{d\Omega}\le C\min(1,\sqrt\delta).
\end{equation}

Unlike the mass-gap proof, we do not interpolate the
gap-divided second primitive of curvature. Set
$e=w_1-w_2$, $u=U_1-U_2$, $v=D_1-D_2$,
$o=\Omega_1-\Omega_2$, and $\eta=d\mathcal C$.
Exact product differences in \eqref{curidentity} yield
\begin{align}
 \eta&=-6e''-A_e e'-A_u u'-A_v v'+A_o o'+J_0,\label{curcontrast}\\
 A_e&=6(w_1'+w_2')+2U_1',&
 A_u&=2w_2'+(U_1'+U_2')/6,\notag\\
 A_v&=(D_1'+D_2')/2,&
 A_o&=r_2^2(\Omega_1'+\Omega_2')/2,\notag\\
 J_0&=(r_1^2-r_2^2)(\Omega_1')^2/2 .&&\notag
\end{align}
Each of the four multipliers is uniformly $C^1$ using precisely
the physical $C^2$ caps; $\norm{J_0}\le C\norm{dr}$.
Here $J_0$ is a curvature remainder, not the magnetic coefficient $J$.
Every contrast vanishes at the inner anchor, and $e'(0)=0$.
For any of these multipliers $A_*$ and corresponding
$p=e,u,v,o$, integration by parts gives
\begin{equation}\label{curIBP}
 H(A_*p')(y)=\int_0^y [A_*(x)-(y-x)A_*'(x)]p(x)\dd x.
\end{equation}
The upper boundary term vanishes from the factor $y-x$, the
lower from $p(0)=0$. Also
$He''(y)=e(y)-e(0)-ye'(0)=e(y)$.
Applying $H$ to \eqref{curcontrast} and using
\eqref{curIBP}, the $u,v,o$ terms are bounded by a fixed multiple
of $E$, and $HJ_0$ by $L^2\norm{J_0}/2$. The $e$ term remains
a Volterra integral. Thus
\[
 |e(y)|\le C\left(\norm{H\eta}+E+\int_0^y|e(x)|\dd x\right).
\]
Gronwall on the fixed interval gives
\begin{equation}\label{curwbound}
 \norm{e}\le C(\norm{H\eta}+E)
       \le C(\delta/\Delta_\xi+\sqrt\delta).
\end{equation}
All constants are independent of the positive gap. No higher
metric jets, derivative of curvature, smallness of the quadratic
multipliers or positive-definiteness of the twist term enter.
Only the inner anchor is needed in this comparison.
The maps in \eqref{curinverse} for the three scales are uniformly
Lipschitz on the fixed bounded-variable domains, so their joint
compatibility diameter has the order in the upper bound of
\eqref{currate}, using the caps for saturation. A deterministic
estimator selecting any compatible admissible world (arbitrary
output on infeasible observations) attains that bound, since the
true world is compatible. This is an existence estimate, not a
particular numerical algorithm or stochastic measurability result.

\subsection{Two exact physical lower pairs}\label{curlower}

For the lower bounds we use the upper half of \eqref{curprimitive}
on exact nonlinear data differences. If all selected complex
distances are at most $2\delta$, the coordinatewise real/imaginary
midpoint is compatible with both worlds. The triangle inequality
forces at least half their separation for each individual scale
in one of the worlds, and also bounds the joint risk from below.
Constants below may depend on the fixed prior and menu but not
the gap or noise.

\paragraph{Common conformal scale: linear gap cost and exact alias.}
Compare the flat zero-potential and zero-scalar baseline with
\[
 (N,R,Z)=(a,R_0a,a),\quad a=1+\epsilon b_0,qquad
 \Omega=\Phi=\Psi=0 ,
\]
where $b_0$ is a fixed nonzero real smooth compact bump strictly
inside the free interval and $0<\epsilon\le\epsilon_0$.
Both ratios are constant, $S=S_0a$, and
$\mathcal C_a=-6a''/a$. Retune a single ordinary scalar in the
perturbed world:
\begin{equation}\label{curgapV}
 V_a=\frac{\mu-a''/a-\xi_0\mathcal C_a}{a^2}-\mu
     =\frac{\mu+(6\xi_0-1)a''/a}{a^2}-\mu .
\end{equation}
For every mode $dB_m=0$, $dQ_{0,m,l}=0$ and
$dQ_{1,m,l}=\Delta_\xi\mathcal C_a$ (perturbed minus flat).
This compensation is the same for all modes and both probes.
All six field changes are $O(\epsilon)$ in $C^2$,
$V_a,\mathcal C_a=O(\epsilon)$ in sup uniformly over the bounded
couplings. Fixed small $\epsilon_0$ ensures the product and scalar
slack, positivity $\mu+V_a\ge\mu/2$, and even positivity with
the curvature term if desired. Both collars and exterior agree,
$R|\Omega|<N$ and denominators are positive. Since a nonzero
compact smooth bump cannot have identically zero second derivative,
the scalar curvature varies from the flat value somewhere.

Equation \eqref{curprimitive} bounds every record contrast by
$K_g\Delta_\xi\epsilon$ for some fixed $K_g>0$.
The three respective separations are
$\epsilon\norm{b_0}$, $R_0\epsilon\norm{b_0}$,
$\epsilon\norm{b_0}$. For $\delta>0$ set
$\epsilon=\min(\epsilon_0,2\delta/(K_g\Delta_\xi))$.
The midpoint argument bounds each risk below by
$c_g\min(1,\delta/\Delta_\xi)$.

At exactly zero gap the same positive-separation flat/bump pair
has identical full boundary map, not just the five ramp traces.
To see the whole-map assertion, for any admissible base world and
smooth positive compact conformal rescaling $\widetilde g=a^2g$
($a-1$ supported inside the free interval), keep the electromagnetic
one-form, and let $\widetilde S=aS$ and
$\widetilde{\mathcal C}=\widetilde N^2
\operatorname{Scal}(\widetilde g)$. At the single common coupling
choose
\begin{equation}\label{curlift}
 \mu+\widetilde V=
 \frac{S''/S+N^2(\mu+V)+\xi_0\mathcal C
              -(aS)''/(aS)-\xi_0\widetilde{\mathcal C}}{a^2N^2}.
\end{equation}
With $\mathcal D_S v=S^{-2}\partial_x(S^2v_x)$,
the exact product identity is
\[
 \mathcal D_{aS}(\mathcal U/a)
 =a^{-1}\mathcal D_S\mathcal U-a^{-2}\mathcal U\mathcal D_S a,
 \qquad
 \mathcal D_S a/a=(aS)''/(aS)-S''/S .
\]
The tangential operators in \eqref{curphysicalpde} commute with
$a^{-1}$, and the ratio weights and $\Omega$ are unchanged.
The scalar retuning cancels exactly the radial and curvature
multipliers, so $\widetilde{\mathcal U}=\mathcal U/a$ intertwines the
full physical equations, before any Fourier restriction.
On open collars $a=1$, preserving Dirichlet fields, area and
physical normals; extend $a=1$ outside. By causal uniqueness
(and the same finite-energy weak formulation) the explicitly
legal flat/bump pair has identical causal boundary maps for
arbitrary admissible boundary drives at equal coupling.
This does not assert admissibility of every retuning about
every base world, nor invariance of calibrated interior drives.
At positive gap with independent unknown scalars per probe,
one could retune \eqref{curlift} separately with $\xi_j$ instead
of $\xi_0$, showing why the shared nuisance is essential.

\paragraph{Opposite log-scale profiles: gap-independent floor.}
Choose $x_*$ in the free interval, $0<h\le h_0\le1$ such that the
whole support window lies strictly inside it, and nonzero real
$\psi\in C_c^\infty(-1,1)$. Let $\gamma>0$ be fixed small and put
\[
 t_h(x)=\gamma h^2\psi''((x-x_*)/h),\qquad
 s_h(x)=\operatorname{arsinh}(t_h(x)).
\]
The two worlds indexed by $\sigma=\pm1$ use $s=\sigma s_h$ and
\begin{align}
 U&=\log R_0+s,& D&=\log R_0,& w&=\tfrac13\log R_0,\notag\\
 N&=e^{-s/3},& R&=R_0e^{s/6},& Z&=e^{s/6},\label{curparity}\\
 \Omega&=\Phi=\Psi=0.&&&&\notag
\end{align}
Their ratios are $r=R_0e^{s/2}$ and $\zeta=e^{s/2}$.
Crucially, \eqref{curidentity} gives
$\mathcal C=-(s_h')^2/6$ in both worlds \emph{exactly};
it is the weighted curvature, not necessarily the unweighted
scalar curvature, that agrees. Also $S=S_0e^{s/6}$ and
$S''/S=s''/6+(s')^2/36$. Choose one scalar per world, used by
both probes in every mode:
\begin{equation}\label{curparityV}
 V_\sigma=\frac{\mu-s''/6-(s')^2/36-\xi_0\mathcal C}{N^2}-\mu .
\end{equation}
Then $B_m=0$ and the exact reduced coefficients are
\[
 Q_{j,m,l}=\mu+j\Delta_\xi\mathcal C+
                 (m^2R_0^{-2}+l^2)e^{-\sigma s_h}.
\]
In particular the zero-mode coefficients coincide at both couplings.

For admissibility,
$\norm{t_h}=O(\gamma h^2)$,
$\norm{t_h'}=O(\gamma h)$,
$\norm{t_h''}=O(\gamma)$.
The formulas
\[
 s_h'=\frac{t_h'}{\sqrt{1+t_h^2}},\qquad
 s_h''=\frac{t_h''}{\sqrt{1+t_h^2}}
       -\frac{t_h(t_h')^2}{(1+t_h^2)^{3/2}}
\]
give the same bounds for the corresponding jets of $s_h$.
The physical scale perturbations are $O(\gamma)$ in $C^2$,
$\mathcal C=O(\gamma^2 h^2)$ and $V_\sigma=O(\gamma)$ in sup
uniformly over the fixed bounded couplings. A single fixed small
$\gamma$ therefore ensures positivity of scales, all fixed
product and scalar caps and $\mu+V_\sigma\ge\mu/2$;
it may be chosen small enough for positivity of the total
curvature-modified mass as well. The shift constraint is automatic,
and all perturbations vanish on both collars. The scalar has no
uniform higher-derivative constraint; each is smooth.

Taking plus minus minus, the hyperbolic-sine parametrization
gives an exact signed contrast without a nonlinear moment error:
\begin{equation}\label{curmom}
 dQ_{j,m,l}=-2(m^2R_0^{-2}+l^2)\sinh(s_h)
            =-2(m^2R_0^{-2}+l^2)t_h .
\end{equation}
Because $t_h$ is the second derivative of
$\gamma h^4\psi((x-x_*)/h)$, whose value and first derivative
vanish at the anchor, both signed moments vanish,
$\int_0^L t_h\dd x=\int_0^L xt_h\dd x=0$, and
\[
 Ht_h(y)=\gamma h^4\psi((y-x_*)/h).
\]
This identity holds also beyond the support, not only locally.
All $P dB=0$, hence the actual full complex waveform differences
are at most $K_s h^4$ in every channel by \eqref{curprimitive},
uniformly in the gap. The three absolute-scale distances are
$2\norm{\sinh(s_h/3)}$, $2R_0\norm{\sinh(s_h/6)}$,
$2\norm{\sinh(s_h/6)}$. Since the compact nonzero profile has
$\psi''\not\equiv0$, $\norm{s_h}\asymp\gamma h^2$, so each
distance is bounded below by a fixed positive multiple of $h^2$.
For $\delta>0$ take $h=\min(h_0,(2\delta/K_s)^{1/4})$.
This yields $c_s\min(1,\sqrt\delta)$ for all three scales separately
and jointly.

Combining the two lower mechanisms with the smaller fixed
constant uses, for nonnegative $a,b$, the identity
\[
 \max(\min(1,a),\min(1,b))=\min(1,\max(a,b)).
\] The upper comparison and exact uniqueness
at $\delta=0$ complete Theorem~\ref{curriskthm}.
Both constructions also apply to any other fixed finite menu
of these two probes, with menu-dependent constants, because
their operator contrasts were computed for every mode.
No growing-menu uniformity or characterization of minimal
curvature menus is implied.

\subsection{Comparison, reproducibility and scope}\label{curscope}

For small $\delta>0$, the square-root ratio floor dominates for
$\Delta_\xi\gtrsim\sqrt\delta$; the linear inverse-gap term
dominates for $\delta\ll\Delta_\xi\ll\sqrt\delta$;
order-one ambiguity persists for $\Delta_\xi\lesssim\delta$.
Along arbitrary joint positive-gap paths within the bounded
gap range, uniform consistency holds exactly when
$\delta/\Delta_\xi\to0$ (which also implies $\delta\to0$).
In contrast, the two-mass Theorem~\ref{axriskthm} has the
sharp absolute-scale law $\min(1,\sqrt{\delta/\Delta})$:
the mass difference isolates $N^2$ only through its double
primitive. Here the response contains a second derivative of
the mean log scale $w=(\log N+\log R+\log Z)/3$, which is
recovered directly after anchored double integration, and the
remaining derivative products are controlled by \eqref{curIBP}
and Volterra Gronwall. Thus there is a linear gap penalty rather
than an interpolated square-root gap penalty, with a separate
square-root optical-ratio floor. This compares response laws in
two specified, calibrated experiments; differently dimensioned
mass and curvature gaps are not numerically interchangeable.

The conformal curvature transformation is classical
\cite{currygover2014}; the stationary Lorentzian twist and
the cancellation in \eqref{curidentity} are calculated above.
Liimatainen and Oksanen \cite[Prop.~2.1 and Eqs.~(8)--(10)]{liimatainen2022}
use the conformal wave transformation for pure-wave inverse
counterexamples with wave-harmonic conformal factors; in four
dimensions their reciprocal field scaling agrees with our
intertwining after converting the wave-operator sign convention.
Here instead a supported stationary conformal factor pays the
zeroth-order difference through a retuned ordinary scalar.
Their result neither establishes nor contradicts this shared
rough-material, two-coupling risk law. Eskin
\cite{eskin2017general} gives a broader boundary-control treatment
of hyperbolic operators with geometric and electromagnetic
coefficients, under different boundary-data, regularity, time
and gauge contracts. We do not infer a general inverse theorem
from these works. The comparison is focused, not a priority review.

The E03 R01 analytic record and independent R02 scoped analytic
PASS were authenticated in preparing this extension. The original
diagnostics test the full coordinate Ricci contraction and the
independent proper-radial slice calculation respectively, as well
as the radial amplitude, signed temporal square, cancellation,
anchored integration and both exact compensations including the
nonunit radius and signed compact moments. These are exact
algebra checks, not numerical proofs of uniform inequalities;
the analytic proof above and the inherited Lemma~\ref{complexsplit}
supply those inequalities. Earlier raw audit archives not contained
in the authenticated predecessor are not freshly certified here.

The two preceding experiments retain their respective rank
necessity statements and hypotheses. The present section shows
sufficiency of the canonical five curvature channels only.
It supplies absolute-scale noisy risks, not a new noisy risk
theorem for every physical field. It assumes known equal mass
and charge, known distinct signed couplings, the shared scalar
within each world, fixed calibrated modes, optical coordinate,
gauge, phase and collars, coherent continuous complex normal
records, and the stated caps and slack. It supplies no finite-tag
or magnitude-only theorem, no statistical/adaptive exposure law,
no general metric or coordinate/gauge classification, no
uncalibrated or interior-probe result, no Einstein dynamics,
and no evidence of availability of such equal-mass equal-charge
probes with distinct curvature responses in the same material.
No external submission or release is represented by this revision.

\section{Exact curvature-menu rank and intrinsic geometric aliases}\label{currank}

The preceding section proves the canonical curvature-ruler risk
theorem; its restriction to that design is intentional. We now close
the remaining \emph{exact} design question in the same physical class.
Unlike the mass column of Section~\ref{axrank}, the curvature column
is constrained by a differential geometric identity. Necessity
therefore requires a physical realization of the null direction,
not just a rank count.

\subsection{Fixed-menu contract and theorem}

Retain \eqref{axmetric}, \eqref{curkg}, their curvature convention and
the calibration of Section~\ref{curcontract}: $x\in[0,L]$, calibrated
$t$, angular period $2\pi$, fixed axial period $Z_{\rm per}$,
$A=\Phi\,dt+\Psi\,d\phi$, $A_x=A_z=0$. The six real coefficients
$(N,R,Z,\Omega,\Phi,\Psi)$ obey the fixed $C^2$ caps, uniform
positive scale bounds, $R|\Omega|<N$ and the two fixed collars
$(1,R_0,1,0,0,0)$, where $R_0>0$ need not equal one.
The free interval has nonempty interior. The common known
mass-squared $\mu>0$ and charge $q\ne0$ are the same for all probes.
The real continuous ordinary scalar $V$ has a fixed sup cap and
$\mu+V>0$; it is shared by all probes and sectors within a world,
but can differ between worlds. No common continuity modulus is
assumed for $V$. The geometry and potentials are external.

Instead of \eqref{curmenu}, fix any finite list of legal labels
$(\xi_i,m_i,l_i)$, with $m_i\in\mathbb Z$ and
$l_i\in(2\pi/Z_{\rm per})\mathbb Z$. In the literal two-probe
contract the couplings are $\xi_0,\xi_1$ as in
Section~\ref{curcontract}, with the degenerate zero-gap case also
allowed here. The exact argument works as well for a prescribed
finite list of bounded real signed couplings at the same mass and
charge; $\xi_0$ is a fixed known reference, not necessarily observed.
Use the same per-probe superposition of selected Fourier labels
with known nonzero amplitudes and the same ramp $f(t)$, equal to $t$
on $[0,2L]$, zero in the past and subsequently tapered in $H^1$.
Use zero past, no incoming wave, transparent continuation and
normalized coherent complex physical normal records through $2L$.
Duplicated labels add no information; an empty list is included
in the classification. No uniformity over changing lists is assumed.

Put
\begin{equation}\label{e04matrix}
 M_{i,:}=(1,m_i,m_i^2,l_i^2,\xi_i-\xi_0).
\end{equation}

\begin{theorem}[Exact curvature-menu completeness]\label{e04thm}
Under these hypotheses, with independent nondegenerate product
$C^2$ slack about the flat baseline for smooth supported physical
perturbations and positive sup slack about zero for supported
continuous $V$ as in Section~\ref{curcontract}, the following
are equivalent:
\begin{enumerate}
\item The fixed menu determines all seven physical fields
$(N,R,Z,\Omega,\Phi,\Psi,V)$ exactly.
\item It determines the three absolute scales and the angular
drift jointly.
\item It determines the three absolute scales $N,R,Z$ jointly.
\item $\operatorname{rank}_{\mathbb R}M=5$.
\end{enumerate}
If the rank is deficient, arbitrarily near the flat baseline
there are two smooth admissible worlds with identical selected
reduced operators (including the temporal square), hence
identical selected normal records, even for arbitrary admissible
causal boundary drives restricted to those sectors with a common
continuation. Their ordinary scalar curvatures differ at some
calibrated point, and the finite cylinders with radial boundaries
have unequal boundary-normal crossing lengths. They are therefore
nonisometric even without fixing the boundary markings.
The sufficiency direction uses only the caps.
\end{theorem}

In particular, five labels are necessary and sufficient for complete
exact recovery in this class. This is a statement about jointly
determining the scales, not about ambiguity of every individual
field in every deficient design. The nonisometry assertion concerns
the finite manifolds with radial boundary; it is not a claim about
arbitrary larger extensions, horizon relocation or unrestricted
spacetime isometry classes.

\subsection{Exact single-channel transfer and full-rank inversion}

For clarity we give the modal reduction and geometric inversion
in the notation of this section. Define
\[
 S=\sqrt{RZ},\quad S_0=\sqrt{R_0},\quad
 T=N^2/R^2,\quad K=N^2/Z^2,\quad W=\Phi+\Omega\Psi,
 \qquad \mathcal C=N^2\operatorname{Scal}(g).
\]
Here and below $\mathcal C$ denotes the \emph{weighted} curvature,
not the ordinary scalar curvature.
The determinant is $-N^4R^2Z^2$; the inverse $(t,\phi)$
entries are $-N^{-2},-\Omega N^{-2},R^{-2}-\Omega^2N^{-2}$.
The remaining diagonal inverse entries are $N^{-2},Z^{-2}$.
Multiplying the charged wave equation by $N^2$ gives the
radial operator $(RZ)^{-1}\partial_x(RZ\partial_x)$,
temporal operator $-(D_t+\Omega D_\phi)^2$, angular and
axial operators $TD_\phi^2,K\partial_z^2$, and zeroth-order
term $-N^2(\mu+V)-\xi\mathcal C$.
Only the tangential derivatives commute with the $x$-dependent
coefficients. For the harmonic $(S_0/S)e^{i(m\phi+lz)}u$,
the radial divergence becomes $(S_0/S)(u_{xx}-(S''/S)u)$
times the harmonic. Thus
\begin{align}
 u_{tt}-u_{xx}+2iB_m u_t+(Q_{\xi,m,l}-B_m^2)u&=0,\notag\\
 B_m&=m\Omega-qW,\label{e04b}\\
 Q_{\xi,m,l}&=S''/S+N^2(\mu+V)+\xi\mathcal C
                       +T(m-q\Psi)^2+Kl^2.\label{e04q}
\end{align}
At the inner collar, $S=S_0$, $S'=0$, $N=1$ and $A_x=0$.
Fourier projection of the positive-$x$ physical unit normal
$N^{-1}D_x$ with known periodic measure and division by the known
amplitude gives precisely $u_x(0,t)$. The known area and outward
sign can equivalently be corrected. Thus the record is
$F(t)=u_x(0,t)+f'(t)$ with the inherited right convention at zero.

For differences $\Delta G=G_+-G_-$, let $Pg(y)=\int_0^y g(x)\dd x$ and
$Hg(y)=\int_0^y(y-x)g(x)\dd x$. In the fixed finite menu,
$B_m$ is real, collar-zero and $C^2$ capped; $Q$ is real,
continuous and sup capped by the physical caps and the fixed
labels. In particular no derivative of $\mathcal C$ or $V$ is
needed. Lemma~\ref{complexsplit}, proved in
Sections~\ref{kernel}--\ref{primitive}, gives
\begin{equation}\label{e04transfer}
 c(\norm{P\Delta B}+\norm{H\Delta Q})
 \le \norm{F_+-F_-}
 \le C(\norm{P\Delta B}+\norm{H\Delta Q}).
\end{equation}
Here the primitive norms are on $[0,L]$, and the complex-modulus
record norm on $[0,2L]$. The signed convolution Wronskian
\eqref{D1} uses $\Delta(Q-B^2)=\Delta Q-(B_++B_-)\Delta B$.
Its diagonal terms in \eqref{signed} are
$-2iC_0(y)P\Delta B(y)$ and $-2C_0(y)H\Delta Q(y)$ with
$|C_0(y)|=1$. The real primitives become orthogonal on rotating
by the conjugate phase. The averaged single and double tails,
including the nonzero moving lower-axis terms and rough limit,
are bounded by the inherited characteristic proof; Volterra
Gronwall yields the lower estimate. No positivity of $Q$,
differentiation of noisy data or inverse theorem for general
DN maps is being invoked. The same causal construction establishes
finite energy, uniqueness and continuation independence through
$2L$. Exact equality in \eqref{e04transfer} gives zero primitives
and hence $\Delta B=\Delta Q=0$ by exact differentiation.

Introduce the shared intercept and angular-odd coefficient
\[
 C_*=S''/S+N^2(\mu+V)+q^2T\Psi^2+\xi_0\mathcal C,
 \qquad J=-2qT\Psi.
\]
Then the exact row equation is
\begin{equation}\label{e04row}
 Q_{\xi,m,l}=C_*+mJ+m^2T+l^2K+(\xi-\xi_0)\mathcal C.
\end{equation}
At rank five a fixed real left inverse recovers
$(C_*,J,T,K,\mathcal C)$ pointwise. Rank five also implies at least
three distinct angular indices: otherwise a nonzero polynomial
of degree at most two vanishes on all sampled $m$.
Two distinct angular values $m_a,m_b$ suffice to recover
\[
 \Omega=(B_{m_a}-B_{m_b})/(m_a-m_b),\qquad
 W=(m_a\Omega-B_{m_a})/q .
\]
These labels need not share the same axial or coupling index.

To recover the absolute scales, put
\begin{gather*}
 n=\log N,\quad r=R/N=T^{-1/2},\quad \zeta=Z/N=K^{-1/2},\\
 a=\log r,\quad b=\log\zeta,\quad U=a+b,\quad D=a-b,
 \qquad w=n+U/3.
\end{gather*}
The real spatial logs $U,D$ are not wave fields or gauge
derivatives. We recall the full geometric identity
\eqref{curidentity}, including its Lorentzian sign.
For the optical metric $\bar g=N^{-2}g=dx^2+H_{ij}dy^i dy^j$
with $H=-dt^2+r^2(d\phi-\Omega dt)^2+\zeta^2 dz^2$,
set $M_s=H^{-1}H'/2$. The radial Christoffel blocks are
$\Gamma^x_{ij}=-H'_{ij}/2$ and $\Gamma^i_{xj}=(M_s)^i{}_j$.
Their radial and tangential Ricci traces sum to
$-2(\operatorname{tr}M_s)'-(\operatorname{tr}M_s)^2
-\operatorname{tr}(M_s^2)$.
In the coframe $(dt,r(d\phi-\Omega dt),\zeta dz)$,
the covariant off-diagonal entries of $H'/2$ are
$-r\Omega'/2$. Raising the first index by
$\operatorname{diag}(-1,1,1)$ yields opposite signs, so
$\operatorname{tr}M_s=U'$ and
$\operatorname{tr}(M_s^2)=a'^2+b'^2-r^2(\Omega')^2/2$.
The conformal formula in four dimensions is
$\mathcal C=\operatorname{Scal}(\bar g)-6(n''+U'n')-6(n')^2$.
Substituting $n=w-U/3$ cancels $U''$ and gives
\begin{equation}\label{e04curv}
 \mathcal C=-6w''-6(w')^2-2U'w'
          -\frac{(U')^2}{6}-\frac{(D')^2}{2}
          +\frac{r^2(\Omega')^2}{2}.
\end{equation}
The positive twist term is a mixed Lorentzian trace, not a
sum of squares of covariant matrix entries.

After recovering $T,K,\Omega,\mathcal C$, the identity becomes
\[
 w''=-\mathcal C/6-(w')^2-U'w'/3
                 -(U')^2/36-(D')^2/12+r^2(\Omega')^2/12.
\]
The calibrated initial conditions are
$w(0)=(\log R_0)/3$, $w'(0)=0$.
The associated first-order system for $(w,w')$ has continuous
$x$-dependence and is locally Lipschitz in the dependent variables;
uniqueness continues over the common interval of admissible
solutions. Existence is supplied by the true admissible world.
We do not assert solvability for inconsistent data.
Finally
\begin{align*}
 N&=e^{w-U/3},& R&=Nr,& Z&=N\zeta,\\
 \Psi&=-J/(2qT),& \Phi&=W-\Omega\Psi,\qquad
 V=\frac{C_*-S''/S-q^2T\Psi^2-\xi_0\mathcal C}{N^2}-\mu .
\end{align*}
The second derivative in the last expression belongs to
the exact recovered $C^2$ scales. Thus rank five implies
all-field uniqueness and both joint uniqueness assertions.
The determinant of \eqref{curmenu} in the stated order is
$2k^3l_1^2\Delta_\xi$; centering the curvature column does not
change rank. A nonzero signed gap in either direction suffices
for that exact design; no gap gives a constant column.

\subsection{A geometric null direction for every deficient menu}

Suppose $\operatorname{rank}M<5$. Choose
$d=(d_c,d_j,d_t,d_k,d_h)\in\ker M$ with at least one of
$d_t,d_k,d_h$ nonzero, as follows. If at least two distinct
angular values occur, any nonzero null vector has this property:
otherwise $d_c+m_i d_j=0$ at two different values forces
$d_c=d_j=0$. If all rows have the single angular value $m_0$,
take $d=(-m_0^2,0,1,0,0)$, including $m_0=0$.
For an empty menu take $d=(0,0,0,0,1)$.
This covers arbitrary correlations, axial sign collisions,
duplicate labels and missing modes. For a single sampled
coupling $\xi_*$ one may in particular take
$(- (\xi_*-\xi_0),0,0,0,1)$, even at zero gap.
No assumption of generic labels or perturbation of the
specified menu is needed.

\subsection{Exact mirrored physical lift and one scalar retune}\label{e04lift}

Let $I$ be an open subinterval strictly within the free interval.
Choose a nonzero real $\psi\in C_c^\infty(I)$ and write
$p=\psi''$ for the spatial profile (not the temporal ramp).
Then $\int p=\int xp=0$ and $Hp=\psi$ everywhere on $[0,L]$,
including after the support. A profile with additional nonzero
integrals will be chosen below. Set $T_0=R_0^{-2}$, $K_0=1$,
$U_0=D_0=\log R_0$ and $w_0=U_0/3$. For real small $\epsilon$
define the real functions
\[
 A_1=\operatorname{arsinh}(\epsilon d_t p/T_0),\quad
 E_1=\operatorname{arsinh}(\epsilon d_k p/K_0),\quad
 e=-\epsilon d_h\psi/6.
\]
The symbol $A_1$ here is a ratio log perturbation, not the
electromagnetic one-form. For $\sigma=\pm1$ set
\begin{align}
 T_\sigma&=T_0e^{\sigma A_1},&
 K_\sigma&=K_0e^{\sigma E_1},&
 w_\sigma&=w_0+\sigma e,\notag\\
 U_\sigma&=U_0-\sigma(A_1+E_1)/2,&
 D_\sigma&=D_0-\sigma(A_1-E_1)/2,&
 \Omega_\sigma&=W_\sigma=0.\label{e04mirror}
\end{align}
The positive ratios have products $T_+T_-=T_0^2$ and
$K_+K_-=K_0^2$; the additive contrasts are exactly
\begin{equation}\label{e04ratio}
 T_+-T_-=2\epsilon d_t p,\qquad K_+-K_-=2\epsilon d_k p
\end{equation}
by $\sinh(\operatorname{arsinh} z)=z$.
Set $N_\sigma=\exp(w_\sigma-U_\sigma/3)$,
$R_\sigma=N_\sigma T_\sigma^{-1/2}$ and
$Z_\sigma=N_\sigma K_\sigma^{-1/2}$. This gives genuine smooth
positive metrics with zero drift. The log-scale perturbations
relative to baseline are respectively
\[
 \sigma[e+(A_1+E_1)/6],\quad
 \sigma[e-A_1/3+E_1/6],\quad
 \sigma[e+A_1/6-E_1/3].
\]
All derivative products in \eqref{e04curv} are even in $\sigma$,
because all three log derivatives reverse simultaneously.
In fact
\[
 \mathcal C_\sigma=-6\sigma e''-6(e')^2
       -2U_+'e'-\tfrac16(U_+')^2-\tfrac12(D_+')^2 .
\]
Consequently the \emph{actual} weighted curvature contrast is
\begin{equation}\label{e04curdiff}
 \mathcal C_+-\mathcal C_-=-12e''=2\epsilon d_h p .
\end{equation}
No curvature profile has been imposed independently of the metric.
These identities hold at arbitrary $R_0>0$ and when either
the ratio or the weighted curvature contrast vanishes.

For an independent geometric check at zero shift, introduce
proper radial coordinate $d\rho=N\,dx$ and fiber scales
$F_i=(N,R,Z)$ with signatures $\varepsilon_i=(-1,1,1)$.
The metric is $d\rho^2+\sum_i\varepsilon_iF_i^2dy_i^2$.
Its connection has
$\Gamma^\rho_{ii}=-\varepsilon_i F_i F_{i,\rho}$ and
$\Gamma^i_{\rho i}=F_{i,\rho}/F_i$.
The Ricci contraction is
\[
 \operatorname{Scal}(g)=-2\sum_i\frac{F_{i,\rho\rho}}{F_i}
        -2\sum_{i<j}\frac{F_{i,\rho}F_{j,\rho}}{F_i F_j}.
\]
Writing $h_i=\log F_i$, the weighted second-derivative term is
$h_i''+(h_i')^2-n'h_i'$ and the weighted cross term $h_i'h_j'$.
Substituting $h_i=(n,n+a,n+b)$ and $n=w-U/3$
gives \eqref{e04curv} with $\Omega=0$. Thus the geometric
parity calculation is also verified directly in proper coordinates.

Now prescribe $C_{*,\sigma}=\mu+\sigma\epsilon d_c p$ and
$J_\sigma=\sigma\epsilon d_j p$; choose
\begin{align}
 \Psi_\sigma&=-J_\sigma/(2qT_\sigma),\qquad \Phi_\sigma=0,\notag\\
 V_\sigma&=\frac{C_{*,\sigma}-S_\sigma''/S_\sigma
            -q^2T_\sigma\Psi_\sigma^2-\xi_0\mathcal C_\sigma}
                 {N_\sigma^2}-\mu,\label{e04retune}
\end{align}
where $S_\sigma=\sqrt{R_\sigma Z_\sigma}$.
There is exactly one retuned ordinary scalar in each world,
independent of the row. The retune includes the full Liouville
term, the magnetic square and the reference curvature term,
with its sign. It is valid for either sign of $q$ and $\xi_0$.
Since $\Omega_\sigma=\Phi_\sigma=0$, $W_\sigma=0$ and
$B_{\sigma,m}=0$ for all $m$ despite possibly nonzero $\Psi$.

For each fixed profile, the six smooth field perturbations
are $O(|\epsilon|)$ in $C^2$; positivity follows from the
positive exponentials and zero drift. The curvature and
$S_\sigma''/S_\sigma$ are $O(|\epsilon|)$ in sup norm,
so $V_\sigma=O(|\epsilon|)$ in sup norm. Everything equals
baseline on the fixed collars, including $V=0$.
Choose small nonzero $\epsilon$ using the fixed independent
slack, so all caps hold and $\mu+V\ge\mu/2$.
If desired, the total curvature-modified mass is positive too
for sufficiently small amplitude at the fixed bounded labels;
this extra positivity is not needed by the transfer. No shrinking
support or higher uniform jet assumption is used.

Direct substitution into the true $Q$ equation gives
\[
 Q_{+,i}-Q_{-,i}=2\epsilon p
 (d_c+m_i d_j+m_i^2d_t+l_i^2d_k+(\xi_i-\xi_0)d_h)=0 .
\]
Both temporal coefficients (and thus both temporal squares)
agree exactly. The causal solutions of the identical selected
equations, with the prescribed drive and zero past, have the
same physical normal records: the normalization is exactly one
on the collars. The two worlds can be continued identically
by the flat exterior and $V=0$. Equality then holds for arbitrary
admissible causal boundary drives confined to the selected sectors,
not just the measured ramp, by uniqueness and linearity.
Unselected sectors or separately calibrated interior data need
not agree.

If all scales were equal, their ratios and actual weighted
curvature would be equal, contradicting \eqref{e04ratio} or
\eqref{e04curdiff} for a geometric null and nonzero $p,\epsilon$.
This already proves failure of calibrated joint scale recovery.
A gauge change of $A$ does not change the metric. A boundary-pointwise
isometry would preserve the inward unit-normal geodesics with
proper parameter $\rho$. For these zero-shift worlds the geodesics
have fixed fiber coordinates (see below), and the marked
$t$-translation coefficient would identify $N$ along them.
Since $dx/d\rho=1/N$ from the inner boundary, the optical $x$
would then be identical, as would $R,Z$. This is inconsistent
with the calibrated scale contrast.

There is also a marked local tidal curvature contrast for the
flat-reference lift: the radial-fiber orthonormal components are,
up to the fixed fiber signature, $-F_{i,\rho\rho}/F_i$.
The first-order log-scale perturbations are
$\sigma\epsilon H_i$ with
\[
 H_N=v+(a_1+b_1)/6,\quad H_R=v-a_1/3+b_1/6,\quad
 H_Z=v+a_1/6-b_1/3,
\]
where $v=-d_h\psi/6$, $a_1=d_t p/T_0$, $b_1=d_k p/K_0$.
The linear map from $(v,a_1,b_1)$ to these three $H_i$ is
invertible. Some compact nonzero $H_i$ has nonzero second
derivative at a fixed point, and the leading tidal contrast
there is $2\epsilon H_i''$ up to sign. In particular each
nontrivial sign world is nonflat somewhere: flatness forces
the three $F_i$ to be affine in proper radius by the radial
curvature components, and their constant collars force them
constant.

But a calibrated difference alone need not exclude an unmarked
isometry. For example let $R_0=1$ and $Z_{\rm per}=2\pi$,
and take the four rows
$(m,l,\xi-\xi_0)=(0,0,0),(1,1,0),(-1,-1,0),(0,0,\Delta_\xi)$
with $\Delta_\xi\ne0$. The rank is four and
$d=(0,0,1,-1,0)$ is a null vector. For the flat-reference
lift $A_1=-E_1$, $N_\pm=1$, and the two circles exchange
their scales between signs. Exchanging the circles is an
unmarked isometry, and the ordinary scalar curvatures coincide
pointwise. The stronger geometric assertion in
Theorem~\ref{e04thm} therefore requires the following refinement.

\subsection{One smooth two-zero-moment profile with signed asymmetry}

Work first on the real line. The step function $p_0=2$ on
$(-1,1)$, $p_0=-1$ on $(-3,-1)\cup(1,3)$ and zero elsewhere has
\[
 \int p_0=\int xp_0=0,\qquad
 \int x^2p_0=-16,\qquad \int p_0^3=12.
\]
Convolve with a nonnegative even compact smooth mollifier
of mass one and sufficiently small support. The two zero
moments persist; the second moment remains $-16$
by expanding $(x+y)^2$ and using the two zero moments.
Convergence in $L^3$ implies convergence of the cubic integral,
so it stays nonzero for small smoothing. The signed profile
is asymmetric in its positive and negative amplitudes even
though this precursor is spatially even. If a spatially
asymmetric profile is also desired, add a sufficiently small
nonzero second derivative of a smooth bump in a disjoint
interval of different support length. It preserves the two
zero moments by integration by parts and the nonzero integrals
by continuity; the unequal support components preclude a
reflection symmetry. Only the resulting smooth profile is used.
Translate and rescale the support strictly into $I$; by the
two zero moments the second moment changes by only a nonzero
scale factor, and the cubic integral also changes by a
nonzero scale factor. Fix the resulting $p$ independent of
$\epsilon$. Its double primitive $\psi=Hp$ is smooth and
supported in the interior subinterval containing the support
of $p$ because the two moments vanish. Integrating
$p=\psi''$ twice by parts gives
\begin{equation}\label{e04moments}
 \int\psi=\tfrac12\int x^2p\ne0,\qquad \int p^3\ne0 .
\end{equation}
All integrals in the following construction can now be
taken over $[0,L]$.

\subsection{Nonzero ordinary curvature and crossing length}\label{e04width}

\paragraph{Case $d_h\ne0$.}
Retain the flat-reference lift. Its lapse is
$N_\sigma=\exp(\sigma H_\epsilon)$, where
$H_\epsilon=e+(A_1+E_1)/6$.
The proper radial crossing length of the finite cylinder is
$\mathcal L_\sigma=\int_0^L N_\sigma\,dx$.
For a fixed bounded spatial profile the functions of $\epsilon$
in $H_\epsilon$ and $\sinh H_\epsilon$ are analytic near zero,
odd and have uniform Taylor remainders on the interval.
Using $\int p=0$,
\begin{equation}\label{e04widthfirst}
 \mathcal L_+-\mathcal L_-
   =2\int\sinh H_\epsilon
   =-\frac{\epsilon d_h}{3}\int\psi+O(\epsilon^3).
\end{equation}
The leading coefficient is nonzero by \eqref{e04moments}.
Also $N_\sigma=1+O(\epsilon)$ and
$\mathcal C_\sigma=\sigma\epsilon d_h p+O(\epsilon^2)$, so
\[
 \operatorname{Scal}(g_+)-\operatorname{Scal}(g_-)
   =2\epsilon d_h p+O(\epsilon^2).
\]
At a fixed point where $p\ne0$ this is nonzero for small
nonzero $\epsilon$. This includes the pure curvature null
at a single sampled coupling or zero coupling gap.

\paragraph{Case $d_h=0$.}
At least one of $d_t,d_k$ is nonzero. We must prevent exact
lapse cancellation on the ratio-only path, without losing the
zero weighted-curvature contrast. Choose positive constants
$T_c,K_c$ close to $T_0,K_0$, with $K_c=K_0=1$, such that
\[
 \alpha=d_t/T_c,\qquad \beta=d_k/K_c,qquad \alpha+\beta\ne0 .
\]
Take $T_c=T_0$ if the original sum is nonzero. Otherwise
both null components are nonzero, and an arbitrarily small
nonzero change of $T_c$ breaks the cancellation. Choose a
fixed smooth cutoff $0\le\chi\le1$ compactly supported in
the free interval and identically one on an open neighborhood
of the entire supports of $p$ and $\psi$. Set
\[
 \bar T=T_0+(T_c-T_0)\chi,\quad \bar K=1,\quad
 N_{\rm ref}=1,\quad R_{\rm ref}=\bar T^{-1/2},\quad
 Z_{\rm ref}=1,\quad w_{\rm ref}=U_{\rm ref}/3 .
\]
The reference drift is zero and
$U_{\rm ref}=-\frac12\log(\bar T\bar K)$,
$D_{\rm ref}=-\frac12\log(\bar T/\bar K)$.
Use the same mirrored construction with spatial references:
\begin{align}
 A_1&=\operatorname{arsinh}(\epsilon d_t p/\bar T),&
 E_1&=\operatorname{arsinh}(\epsilon d_k p/\bar K),\notag\\
 T_\sigma&=\bar T e^{\sigma A_1},&
 K_\sigma&=\bar K e^{\sigma E_1},\notag\\
 w_\sigma&=w_{\rm ref},&
 U_\sigma&=U_{\rm ref}-\sigma(A_1+E_1)/2,\notag\\
 D_\sigma&=D_{\rm ref}-\sigma(A_1-E_1)/2,&
 \Omega_\sigma&=W_\sigma=0 .\label{e04plateau}
\end{align}
Define the physical scales as before. The ratio contrasts
\eqref{e04ratio} hold exactly everywhere. On the support
neighborhood the reference is constant, so the quadratic
parity calculation applies unchanged and the two weighted
curvatures coincide. Outside the support the two metrics
equal the common reference, including its transition zones.
In particular no nonzero reference derivative overlaps a
nonzero perturbation derivative, and
$\mathcal C_+-\mathcal C_-=0$ on the whole interval.
Keep $C_{*,\sigma}$, $J_\sigma$ and the retune
\eqref{e04retune} unchanged. The transition zones simply
have the same retuned scalar in both worlds; the selected
operator equalities still hold exactly. All physical changes
are $O(|T_c-T_0|+|\epsilon|)$ in $C^2$ and the scalar
has that bound in sup norm, with fixed cutoff and profile.
For any prescribed neighborhood first choose the reference
deformation sufficiently small and then the nonzero
$\epsilon$ sufficiently small. Both worlds satisfy the
original fixed prior and exact collars; there is no new
prior or row perturbation.

On the support, $N_\sigma=e^{\sigma H_\epsilon}$ with
$H_\epsilon=[\operatorname{arsinh}(\epsilon\alpha p)+
\operatorname{arsinh}(\epsilon\beta p)]/6$; outside it
$N_\sigma=1$. Expand the exact difference of exponentials
at $z=\epsilon p$:
\begin{align*}
 2\sinh H_\epsilon
  &=\frac{\alpha+\beta}{3}z+c_3 z^3+O(z^5),\\
 c_3&=-\frac{\alpha^3+\beta^3}{18}
                         +\frac{(\alpha+\beta)^3}{648}\\
    &=-\frac{(\alpha+\beta)
             [8(\alpha+\beta)^2+27(\alpha-\beta)^2]}{648}.
\end{align*}
The factor is nonzero exactly when $\alpha+\beta\ne0$.
All remainders are uniform for the fixed bounded profile,
and odd parity excludes even powers. Integrating the linear
term gives zero; thus
\begin{equation}\label{e04widthcubic}
 \mathcal L_+-\mathcal L_-=c_3\epsilon^3\int p^3+O(\epsilon^5)
 \ne0
\end{equation}
for sufficiently small nonzero $\epsilon$, by
\eqref{e04moments}. A zero-mean profile alone would not
establish this cubic witness.

The actual scalar curvature also differs at a calibrated point.
Choose $x$ with $p(x)p'(x)\ne0$; such a point exists for a
nonzero smooth compact function, since otherwise $(p^2)'$
would be identically zero. On the constant reference plateau,
$w'=w''=0$, and hence in both signs
\[
 \mathcal C=-\tfrac16(U_+')^2-\tfrac12(D_+')^2
       =-[(A_1')^2-A_1'E_1'+(E_1')^2]/6.
\]
At that point at least one ratio derivative is nonzero;
the quadratic form is strictly positive, so $\mathcal C<0$.
Oddness and strict monotonicity of $\operatorname{arsinh}$
give $H_\epsilon\ne0$ when
$(\alpha+\beta)\epsilon p\ne0$. Therefore dividing the
same nonzero weighted curvature by the unequal positive
$N_\sigma^2$ gives different ordinary scalar curvatures.

For an exact nonunit illustration, let $R_0=2$,
$Z_{\rm per}=4\pi$ and take the rank-four rows
$(0,0,0),(1,1/2,0),(-1,-1/2,0),(0,0,\Delta_\xi)$ in
$(m,l,\xi-\xi_0)$ order. A null vector is $(0,0,1,-4,0)$;
the baseline $T_0=1/4$ gives $\alpha=4,\beta=-4$.
The illustrative plateau $T_c=1/3$, $K_c=1$ gives
$\alpha=3,\beta=-4$, hence $c_3=1331/648$.
The exact contrasts $2\epsilon p,-8\epsilon p$ cancel in
$\Delta T+\Delta K/4$, and the weighted curvature contrast
is zero. The finite illustrative reference shift is not
required to fit arbitrary slack: an arbitrarily small
nonzero shift from $1/4$ suffices analytically.

\subsection{Intrinsic finite-cylinder qualification}

For each constructed zero-shift cylinder, consider the finite
radial manifold $\mathbb R_t\times[0,L]\times S^1\times S^1$
with its two timelike radial boundaries. An inward unit normal
at either boundary is spacelike. Its unique unit-speed
geodesic keeps $t,\phi,z$ constant: in proper radial coordinate
$g_{\rho\rho}=1$, $g_{\rho i}=0$ and
$\Gamma^a_{\rho\rho}=0$. It moves monotonically in optical
$x$ with $dx/d\rho=\pm1/N(x)$ and first meets the opposite
boundary after affine proper arclength $\mathcal L=\int_0^L N\,dx$,
independent of launch point or side.
Any isometry of the finite manifolds with boundary maps their
boundaries to boundaries, preserves the inward side and unit
normal, and preserves the normal geodesic and its first
boundary-hit parameter. This remains true if the isometry
exchanges boundaries, reverses time or mixes fiber coordinates.
Thus it preserves $\mathcal L$. No minimization over spacelike
curves in a Lorentzian metric is being asserted.
Equations~\eqref{e04widthfirst} and \eqref{e04widthcubic}
exclude such an isometry. The ordinary scalar curvature
contrast at a calibrated point is a distinct statement:
it alone would not exclude an isometry matching different
points. The width argument is the intrinsic witness here.
It does not assert inequivalence of larger boundaryless
extensions that need not preserve the experimental interval,
or a general statement about horizons. Combined with the
exact selected-operator null and the rank-five inversion,
this proves Theorem~\ref{e04thm}.

\subsection{Comparison and limits of the exact design theorem}

The unit-axial Theorem~\ref{thmrank} has four columns and
uses the known axial scale as an absolute ruler. The
two-mass Theorem~\ref{axrankthm} has five columns
$(1,m,m^2,l^2,\mu_i)$; its fifth coefficient is algebraic,
$N^2$, and its physical null lift is different.
In contrast the present fifth coefficient is a second-order
geometric response. Neither a formal null of a freely
assigned curvature field nor a perturbative first-order
cancellation establishes necessity. The simultaneous mirrored
log derivatives, two vanishing moments and reference plateau
realize the exact physical null with both collars and one
shared scalar. Five nominally distinct labels or the presence
of two couplings need not suffice, for example when the
coupling column is proportional to the axial-square column.
Conversely full rank needs no specific same-mode pairing.
At zero gap this exact criterion agrees with the
single-coupling whole-map alias of the preceding section.

Liimatainen and Oksanen \cite[Prop.~2.1, Eqs.~(8)--(10)]{liimatainen2022}
study pure-wave inverse counterexamples for partial boundary
maps. In dimension four their exponent $p=4$ gives a metric
factor $f^2$ and reciprocal field factor $f^{-1}$; the
extra wave term is proportional to the wave operator applied
to $f$. Their wave-harmonic condition cancels it. After
converting the wave-operator sign convention this is consistent
with the conformal intertwining in the preceding section.
Here a supported stationary change instead pays the
zeroth-order difference through the retuned ordinary scalar,
and the two metric worlds cancel multiple labeled responses
along an exact null vector. Their theorem does not give our
finite-label rank classification or finite-boundary width
invariant.

Eskin \cite[Thm.~7.7, proof of Thm.~1.2 and Eq.~(7.26)]{eskin2017general}
uses broad partial DN data for hyperbolic operators, with
time, hyperbolicity, control and time-analytic coefficient
hypotheses. In particular the finite-window equivalence
in Theorem~7.7 is by a boundary-fixed diffeomorphism and
unit-modulus gauge, used in the conjugation (7.26) and
the proof of Theorem~1.2. Those are not our finite selected
Fourier sectors with merely continuous shared material;
the calibrated exact coefficient recovery here is derived
from the inherited causal primitive lemma and the explicit
physical lift, not from that inverse theorem. These are
focused primary comparisons, not a comprehensive priority
or general-isometry survey.

Theorem~\ref{curriskthm} and its canonical sharp law
$\min\{1,\max(\sqrt\delta,\delta/\Delta_\xi)\}$ remain
unchanged for the specified design and bounded positive-gap
contract. The separate two-mass law in
Theorem~\ref{axriskthm} remains
$\min(1,\sqrt{\delta/\Delta})$ for its specified design.
The new theorem is exact, not an arbitrary-menu noise or
conditioning theorem. Left inverses and smallness choices
can depend on the fixed labels; no uniform alias separation,
uniform conditioning or stability for changing menus, large
indices or closing gaps follows from the rank criterion.
The first/cubic Taylor expansions prove geometric
nonvanishing \emph{after} establishing exact operator equality;
they are not approximate forward-data estimates.
A different prior with known $V$, $V$ tied between worlds,
lack of independent slack, unknown probe parameters,
independent interior measurements, intensity-only or
finite-time-tag observations, adaptive/stochastic exposures,
general metrics and coordinate/gauge freedom, Einstein dynamics
or available probe species requires separate analysis.

The E04 R01 and independent R02 scoped analytic PASS were
authenticated against the full Rev3 source archive.
Both original diagnostics accompany the six inherited ones unchanged.
R01 checks the proper-radial Ricci trace, exact ratio and curvature
contrasts, shared retune, rank examples, moments and cubic width.
R02 independently contracts the physical coordinate Ricci tensor
(including twist), and checks the mirrored curvature, signed retune,
nonunit plateau and exponential cubic coefficient.
The universal rank argument, causal transfer, ODE uniqueness,
smooth profile, admissibility and width invariant are analytic,
not conclusions from finite symbolic tests.
See the integration documentation for provenance and replay.
No submission or release is represented.

\section{Finite predetermined exact ramp tags}\label{finitetags}
We now change the observation contract, not the five physical channels:
only finitely many predetermined exact times of each normalized complex
ramp are observed. The continuous-waveform rank and noise results above
remain unchanged. The new question is the uniform separate and joint
absolute-scale risk in this finite information experiment.

\subsection{Observation contract}\label{observation-contract}

Retain the calibrated optical cylinder of Section~\ref{curcontract}
\[
 g=N^2(-dt^2+dx^2)+R^2(d\phi-\Omega dt)^2+Z^2dz^2,
 \quad A=\Phi\,dt+\Psi\,d\phi,
\]
with \(0\le x\le L\), calibrated clock, coordinate, gauge, known angular/axial periods, fixed positive-width collars with \((N,R,Z,\Omega,\Phi,\Psi)=(1,R_0,1,0,0,0)\). Retain the positive scale bounds, \(R|\Omega|<N\), true six-field uniform \(C^2\) jet caps, nonempty free interval and nondegenerate smooth supported product slack about the flat baseline. Real \(V\in C[0,L]\) has only the fixed sup cap and \(\mu+V>0\); one V per world, shared by all channels. For lower bounds the fixed independent positive scalar slack about zero and the supported smooth product slack are essential. The lower perturbations vanish on the collars. There is no uniform continuity modulus or derivative cap on $V$. The known parameters are \(\mu>0,q\ne0,\xi_0,\xi_1=\xi_0+\Delta_\xi\), fixed \(\Delta_\xi>0\) in the allowed range of Section~\ref{curcontract}. Write \(l=l_1\) for the fixed nonzero axial label in \eqref{curmenu}, and retain the nonzero legal \(k\). The five exact normalized signed complex ramp records are in the order
\[
 (\xi_0,0,0),\ (\xi_0,k,0),\ (\xi_0,-k,0),\ (\xi_0,0,l),\ (\xi_1,0,0).
\]
The zero-past, finite-energy tapered ramp equals $t$ on $[0,2L]$; transparent continuation, actual physical normal and Fourier calibration are exactly as in the preceding sections. There is no measurement of time derivatives, no extra time profile, no access beyond 2L. The upper proof uses n tags at \(t_i=2ih,\ i=0,\ldots,n-1,\ h=L/(n-1)\) for $n\ge2$. The known zero-time value could instead be supplied for free; this changes no rates. Each world contributes the full complex number per tag. For a predetermined design $\mathcal D=(t_{c,i})$ (at most $n$ times per channel $c$), let $Y_{\mathcal D}(X)$ be its exact complex vector in physical world $X$.
Define
\[
 \mathcal R_{G,n}=\inf_{\mathcal D}\inf_{\widehat G}
 \sup_X \|\widehat G(Y_{\mathcal D}(X))-G(X)\|_\infty ,
\]
and use the corresponding maximum of the three sup losses for the joint risk. Estimators are deterministic; the design is chosen before seeing data. A fixed-design lower bound implies the infimum lower bound. For a fixed design, any exact compatibility fiber has radius between half its diameter and its diameter, by the triangle inequality and a choice of a compatible world. In particular, choose one compatible world for each possible exact observation and return its scales (arbitrarily define the estimator on impossible data). This is an existence upper bound; no compactness, measurability guarantee or constructive inversion is asserted. Constants may depend on all fixed caps, collar dimensions, L, labels and the fixed gap but not the nuisance modulus, n or the tag locations in the lower bound. Statements are asymptotic; adjust constants for the finitely many small n.

\begin{theorem}[Predetermined exact ramp tags]\label{thm:tags}
Fix the canonical experiment \eqref{curmenu} at a fixed positive coupling
gap $\Delta_\xi$. Under the caps of Section~\ref{curcontract} and its
slack for lower bounds, there are constants $0<c\le C<\infty$ such that
for each $G\in\{N,R,Z,\mathrm{joint}\}$,
\[
 c(n+1)^{-2}\le\mathcal R_{G,n}\le C(n+1)^{-4/3}.
\]
The lower bound holds for every predetermined design of at most $n$
tags per channel; the upper holds on the common uniform grid.
On the restricted prior with known $R/N=R_0$, $Z/N=1$ and $\Omega=0$
identically, and with the same unknown electromagnetic fields and
merely continuous shared scalar, the sharp separate and joint risks
are $\Theta((n+1)^{-2})$. Neither full-prior exponent is asserted sharp.
\end{theorem}

\subsection{Signed reduction and continuous comparison}\label{signed-reduction-and-continuous-comparison}

Put \(S=\sqrt{RZ}, T=N^2/R^2, K=N^2/Z^2, W=\Phi+\Omega\Psi, \mathcal C=N^2\operatorname{Scal}(g)\). The Liouville reduction with harmonic factor \((\sqrt{R_0}/S)e^{i(m\phi+lz)}\) has
\[
 u_{tt}-u_{xx}+2iB_m u_t+(Q_{j,m,l}-B_m^2)u=0,\quad
 B_m=m\Omega-qW,
\]
\[
 Q_{j,m,l}=S''/S+N^2(\mu+V)+\xi_j\mathcal C+T(m-q\Psi)^2+Kl^2.
\]
The calibrated collar gives $F=u_x(0,t)+f'(t)$. Define \(J=-2qT\Psi\), \(C_*=S''/S+N^2(\mu+V)+q^2T\Psi^2+\xi_0\mathcal C\). The exact row equation is \(Q=C_*+mJ+m^2T+l^2K+j\Delta_\xi\mathcal C\). The five-row matrix with columns \((C_*,J,T,K,\mathcal C)\) has determinant \(2k^3l^2\Delta_\xi\) (with the indicated row order). In particular,
\[
 dT=(dQ_++dQ_--2dQ_0)/(2k^2),\quad dK=(dQ_l-dQ_0)/l^2,\quad
 \Delta_\xi d\mathcal C=dQ_1-dQ_0,
\]
where the prefix $d$ always denotes world 1 minus world 2, not the gap (the local excess distance $y-x$ below uses a separate scalar $d$). Also \(d\Omega=(dB_k-dB_{-k})/(2k)\). These combinations remove the actual common intercept, including the ordinary scalar and the Liouville curvature, not fictitiously independent fitted potentials. Section~\ref{currank} proves rank-five necessity and sufficiency for continuous exact records, while Theorem~\ref{curriskthm} gives the canonical continuous bounded-noise scale law \(\min\{1,\max(\sqrt\delta,\delta/\Delta_\xi)\}\). Neither proves a finite sampling rate.

For one channel put \(\beta=B_m, a_j=i\beta_j, c_j=Q_j+a_j'\) (subscript here means world), \(A_j(x)=\exp(-\int_0^x a_j)\), \(C_0=A_1 A_2\), \(\rho=\overline{C_0}\). Thus the phase is unit modulus with uniform \(C^2\) jets. Use the anchored primitives $Pg(y)=\int_0^y g(x)\,dx$ and $Hg(y)=\int_0^y(y-x)g(x)\,dx$. The record contrast is $D(y)=F_1(2y)-F_2(2y)$. The exact signed convolution identity \eqref{D1} (no conjugation inside the Wronskian) is
\[
 D(y)=-\int_0^y[d\beta(x)\,\mathcal S(y,x)+dQ(x)\,\mathcal N(y,x)]dx,
\quad \mathcal S=2i\mathcal M-(\beta_1+\beta_2)\mathcal N,
\]
where \(\mathcal N=G_1*G_2*f\) at time 2y, \(\mathcal M=G_1*G_2*f'\), and G is the auxiliary impulse kernel of the actual channel, not an additional probe. Indeed, \(\partial_x(G_{1,x}*G_2-G_1*G_{2,x})=2i d\beta\,\partial_t(G_1*G_2)+[dQ-(\beta_1+\beta_2)d\beta](G_1*G_2)\). Causality removes the terminal convolution beyond L. The inherited estimates on the closed triangle are \(\mathcal N,\mathcal N_x,\mathcal N_{xx},\mathcal M,\mathcal M_x\) uniformly bounded, with \(\mathcal N(y,y)=0,\mathcal N_x(y,y)=-2C_0(y),\mathcal S(y,y)=2iC_0(y)\). Writing $P_\beta=Pd\beta$ and $p=HdQ$, the full anchored integration by parts, as in \eqref{signed}, gives
\[
 D=-2iC_0P_\beta-2C_0p
       +\int_0^y P_\beta(x)\mathcal S_x(y,x)\,dx
       -\int_0^y p(x)\mathcal N_{xx}(y,x)\,dx.
\]
The terms at zero vanish by the anchors; on the moving diagonal the
$p'\mathcal N$ term vanishes but the $-p\mathcal N_x$ term survives.
Rotation and real orthogonality of the two leading terms followed by Volterra Gronwall give the exact nonlinear comparison
\[
 \|Pd\beta\|+\|HdQ\|\le C\|D\|,
\]
and its reverse inequality. This result uses continuous sup-bounded Q only, and includes both single tails, the product tail and moving lower endpoints.  Norms below are sup norms unless indicated.

\subsection{Preliminary bounds from exact tags}\label{preliminary-bounds-from-exact-tags}

Write the actual impulse as \(G_j(x,t)=A_j(x)\delta(t-x)+1_{t\ge x}b_j(x,t)\); use \(\mathcal K_j(u,v)=b_j(u-v,u+v)\). Section~\ref{kernel} proves uniform continuous first partials and mixed partial of \(\mathcal K_j\) by its Volterra Goursat equation using only bounded c and the jets of a. Consequently \(F_j(t)=\int_0^t b_{j,x}(0,s)(t-s)ds\) (through 2L) and \(F_j''(t)=b_{j,x}(0,t)\) are genuine identities in the physical model. This is an analytic bound, not an estimated derivative from measurements. Hence \(\|D''\|\le C\), derivatives here in y. If both worlds fit the common exact tags, \(D(ih)=0\), the chord remainder gives \(\|D\|\le Ch^2\), \(\|D'\|\le Ch\) on each cell (complex-valued Taylor integral or chord identity). Thus in \textbf{every} channel
\begin{equation}\label{tag:primitive}
 \|Pd\beta\|+\|HdQ\|\le Ch^2.
\end{equation}
Centered first difference of \(Pd\beta\) at distance $s$, using the \(C^2\) cap of \(d\beta\), yields \(|d\beta|\le Ch^2/s+Cs^2\) (averaging over symmetric interval, first moment zero). Select \(s=h^{2/3}\) up to fixed dimensional constants; collars allow the stencil at all free points for sufficiently small h. Thus \(\|d\beta\|+\|d\Omega\|\le Ch^{4/3}\). Curvature cancellation directly gives \(\|Hd\mathcal C\|\le Ch^2/\Delta_\xi\). Using only the old continuous square-root estimate on the ratios would give \(O(h)\). The next subsection improves this by testing the differential Wronskian on the grid \textbf{before} interpolating the common-intercept-cancelled coefficients.

\subsection{Averaged differential Wronskian}\label{averaged-differential-wronskian}

\subsubsection{\texorpdfstring{Tail derivative structure at fixed \(y\)}{Tail derivative structure at fixed y}}\label{tail-derivative-structure-at-fixed-y}

Use temporarily smooth auxiliary coefficients, not necessarily admissible physical worlds. For fixed y,x, d=y-x, differentiating the ramp convolution twice in y gives the following interior-triangle identity with the continuous interior diagonal extension:
\[
 \mathcal N_{yy}(y,x)=4\big[A_1(x)\mathcal K_2(y,d)+A_2(x)\mathcal K_1(y,d)+I(y,x)\big],
\]
\begin{equation}\label{tag:tail}
 I(y,x)=2\int_0^d\mathcal K_1(x+r,r)\mathcal K_2(y-r,d-r)dr.
\end{equation}
The factor 4 is the two differentiations at physical time 2y; factor 2 in I converts excess physical time to r. Differentiating the delta--delta ramp in the interior gives zero; its front is retained in the moving upper boundary when differentiating the integral in D. Also \(\mathcal N_y=2\mathcal M\), \(\mathcal N_y(y,y)=2C_0(y)\). Uniform first tail partials bound \(\mathcal N_{yyy}\) in the interior: differentiate \eqref{tag:tail} with x fixed, retaining the endpoint term of I. Thus \(\mathcal S_y,\mathcal S_{yy}\) are uniformly bounded (use \(\mathcal M_{yy}=\mathcal N_{yyy}/2\)). These bounds require no derivative of Q.

We need a different second derivative than the ramp-averaged \(\mathcal N_{xx}\): the \(x^2\) derivative of \eqref{tag:tail}, not a purported uniform bound on the fourfold derivative of the original ramp. Equation~\eqref{Kpure} explicitly gives for smooth approximants
\[
 \mathcal K_{j,uu}=-\tfrac12 A_j(u-v) M_j(u,v)c_j'(u)+R_{j,u},
\quad \mathcal K_{j,vv}=\tfrac12 A_j(u-v) M_j(v,v)c_j'(v)+R_{j,v},
\]
where \(M_j(u,v)=\exp(-2\int_{u-v}^{u}a_j)\); the remainders, mixed partial, first partials and first derivatives of the phases are all uniformly bounded. In particular the remainders in the source retain the diagonal and lower-axis terms; they contain no \(c\prime\).

At fixed y, the single-tail factors \(\mathcal K_j(y,y-x)\) differentiate only in v. Their second x derivatives have the singular part \(A_j(x)M_j(d,d)c_j'(d)/2\); derivatives of the exterior phases cost bounded terms. Both tails are included. For I, fix r when differentiating x: the first tail varies in u and the second in v with opposite sign. In the integral the second derivative is
\[
 \mathcal K_{1,uu}\mathcal K_2-2\mathcal K_{1,u}\mathcal K_{2,v}+\mathcal K_1\mathcal K_{2,vv}.
\]
For \(F(r,x)=\mathcal K_1(x+r,r)\mathcal K_2(y-r,d-r)\) at fixed \(y\), the exact moving-limit formulas are
\[
 I_x/2=-F(d,x)+\int_0^d F_x\,dr,\qquad
 I_{xx}/2=F_r(d,x)-2F_x(d,x)+\int_0^d F_{xx}\,dr.
\]
Both endpoint terms involve at most first partials, including the total \(r\) derivative at the moving endpoint, so are bounded. For the singular integrands use \(c_1'(x+r)=\partial_r c_1(x+r)\), \(c_2'(d-r)=-\partial_r c_2(d-r)\). Integrate each by parts once in r on $[0,d]$. The two weights, before the overall factor two, are
$-A_1(x)M_1(x+r,r)\mathcal K_2/2$ and
$A_2(x)M_2(d-r,d-r)\mathcal K_1/2$.
For the first, integrate $\partial_r c_1(x+r)$ against its weight,
and for the second integrate $-\partial_r c_2(d-r)$ against its weight.
The resulting signed endpoint brackets and weight-derivative integrals
are uniformly bounded by the phase, first tail partials, fixed jets and
$\|c_j\|_\infty$. Keep both endpoints, including the lower one. Thus \(I_{xx}\) is uniformly bounded, even as \(d\to0\) (no division by d). This is a cancellation in the double-tail term; it is not a uniform pointwise bound on the derivative $c\prime$.

Define real \(L_*(y,x)=\Re[\rho(y)\mathcal N_{yy}(y,x)]\). We have established for smooth approximants
\begin{equation}\label{tag:backward}
 |L_*|+|(L_*)_x|\le C,\qquad
 (L_*)_{xx}=R_*+\Re\sum_{j=1}^2 E_j(y,x)c_j'(y-x),
\end{equation}
where \(|R_*|,|E_j|,|\partial_y E_j|\le C\), with \textbf{explicit} \(E_j=2\rho(y) C_0(x)M_j(y-x,y-x)\). In particular the only unaveraged derivative is at the backward argument y-x, not at an arbitrary point; the y derivative of its weight has no \(c\prime\). The diagonal \(L_*(y,y)\) has a uniform first derivative in y: at d=0 the product term vanishes and the single-tail front values are \(\mathcal K_j(y,0)=-A_j(y)\int_0^y c_j/2\), so the diagonal reduces to \(-2\Re\int_0^y(c_1+c_2)\). One-sided $x$ partials there are bounded. No claim of uniform \((L_*)_{xx}\) is made.

\subsubsection{Compatibility test using broad exact grid differences}\label{compatibility-test-using-broad-exact-grid-differences}

Let $y_i=ih$, choose a radius \(b=mh\) with positive integer $m$ and endpoints in $[0,L]$. Set
\[
 \theta(y)=(b-|y-y_i|)_+/b^2,\quad \|\theta\|_1=1,\quad \|\theta'\|_1=2/b.
\]
The node-exact phase-rotated contrast \(\rho D\) is zero at $y_i$ and both endpoints. Consequently
\begin{equation}
 \int\theta(\rho D)''=[(\rho D)(y_i+b)-2(\rho D)(y_i)+(\rho D)(y_i-b)]/b^2=0.\label{tag:stencil}
\end{equation}
Only compatibility and known tags are used, not values of the unknown phase between tags as measurements. From \eqref{tag:primitive} and the chord bound, integration by parts in y of \(2\rho' D'\) gives
\[
 \int\theta(2\rho'D'+\rho''D)
 =-\int (2\theta'\rho'+\theta\rho'')D,
\]
whose modulus is at most $Ch^2(1+1/b)$. In particular the apparently larger \(O(h)\) from D' is not used. The endpoint terms vanish because $\theta$ vanishes there. This step is valid also on adjacent grid intervals; piecewise linear $\theta$ is absolutely continuous.

Differentiate the exact Wronskian integral twice before any interpolation. With $(d\beta)'$ denoting the spatial derivative,
\[
 D''=-(2i C_0 d\beta)' -d\beta(y)\mathcal S_y(y,y) -2 C_0 dQ(y)
      -\int_0^y(d\beta\,\mathcal S_{yy}+dQ\,\mathcal N_{yy})dx.
\]
The differentiated diagonal has the full derivative of \(2iC_0d\beta\), not a missing temporal-square term. On taking real part after rotation, \(-2i d\beta'\) is purely imaginary and the real phase derivative term is \(-2(\beta_1+\beta_2)d\beta\); all other $d\beta$ terms are bounded by \(C\|d\beta\|\) because the time-differentiated tails are bounded. It follows from \eqref{tag:stencil} that
\begin{equation}
 \left|2\int\theta dQ + \int\theta(y)\int_0^y dQ(x)L_*(y,x)dxdy\right|
 \le C[h^{4/3}+h^2(1+1/b)].\label{tag:average}
\end{equation}
This is a signed real coefficient equation derived without assuming that the raw records themselves have shared additive rough parts.

\subsubsection{Removing the rough derivative by integration}\label{removing-the-rough-derivative-by-integration}

Write \(p=HdQ\), \(p(0)=p'(0)=0\). In \eqref{tag:average}, the nonlocal term equals
\[
 \int\theta(y)\left[p'(y)L_*(y,y)-p(y)(L_*)_x(y,y)+\int_0^y p(x)(L_*)_{xx}(y,x)dx\right]dy.
\]
The first term is integrated by parts in $y$, giving $-\int p(y)(\theta\,L_*(y,y))'\,dy$ with zero tent endpoints; the diagonal and its total derivative are bounded, so its absolute value is at most \(C\|p\|(1+1/b)\). The second and regular integral term cost at most \(C\|p\|\). For each singular term in \eqref{tag:backward}, reverse the triangle integration and integrate in y using \(\partial_y c_j(y-x)=c_j'(y-x)\):
\[
 \int_x^L \theta(y) E_j(y,x)c_j'(y-x)dy = [\theta(y) E_j(y,x)c_j(y-x)]_x^L
 -\int_x^L (\theta' E_j+\theta\partial_y E_j)c_j(y-x)dy.
\]
The lower $y=x$ term is retained, namely $-\theta(x)E_j(x,x)c_j(0)$, and multiplied by p(x) when integrating x. The upper endpoint vanishes because $\theta(L)=0$. The lower term need not vanish, even on a flat collar, and costs \(C\|p\|\), and the integral costs at most \(CL\|p\|(1+2/b)\) after exchanging the order. Therefore, uniformly in the rough coefficients,
\[
 \left|\int\theta\int_0^y dQ L_*\right|\le C\|HdQ\|(1+1/b).
\]
Combining with \eqref{tag:primitive} and \eqref{tag:average} proves the new exact-grid estimate, \textbf{in each actual channel},
\begin{equation}
 \boxed{\left|\int\theta dQ\right|\le C[h^{4/3}+h^2(1+1/b)].}\label{tag:bound}
\end{equation}

Rough limit: for each fixed pair, approximate its imaginary a in \(C^2\) and real $Q$ uniformly by smooth coefficients on a slightly extended interval as in the preceding sections. Their uniform caps suffice; these are analytic approximants, not new admissible probes. The Volterra construction gives uniform convergence of tails and first partials and hence $F,F',F''$, \(\mathcal N_{yy},\mathcal N_{yyy}\), \(\mathcal S_y,\mathcal S_{yy}\) as used above, including the interior diagonal extensions. Apply \eqref{tag:backward}--\eqref{tag:average} before the limit with the actual approximant finite-difference expression in \eqref{tag:stencil}, not assuming exact approximant tag equality. It tends to zero for fixed $n,b$. The singular terms have already undergone integration by parts using bounded c and weights; estimates depend only on caps. Equivalently the integral bound passes directly by convergence of the undifferentiated integral in \eqref{tag:average} and of p.~Hence \eqref{tag:bound} for continuous Q. No bound on derivatives of the smoother approximants or a common modulus of Q has entered.

\subsection{Common-grid cancellations and geometry}\label{common-grid-cancellations-and-geometry}

Use the same $\theta$ in all five channels. Apply the exact row inverse \textbf{at this differential-average level}:
\[
 \int\theta dT=\frac{\int\theta(dQ_++dQ_--2dQ_0)}{2k^2},\qquad
 \int\theta dK=\frac{\int\theta(dQ_l-dQ_0)}{l^2}.
\]
In these exact expressions the rough shared $C_*$ cancels, prior to estimating pointwise coefficients. Each integral is bounded by \eqref{tag:bound}. This uses full signed complex measurements; the phases need not coincide across angular channels. The common scalar is not interpolated. Only after cancellation use the \(C^2\) caps on T,K: their triangular averages differ from center values by at most \(\|dT''\| b^2/12\) and \(\|dK''\| b^2/12\) because the first moment vanishes and the second moment is $b^2/6$. Choose b an integer multiple of h comparable to \(h^{2/3}\) (after fixed length normalization); then
\[
 |dT(y_i)|+|dK(y_i)|\le C[h^{4/3}+h^2/b+b^2]\le Ch^{4/3}.
\]
Fixed collars allow this stencil for all free grid points once h is small; at grid points on collars the contrasts are exactly zero already. Linear interpolation of the \textbf{\(C^2\) coefficient contrasts} between nodes incurs \(O(h^2)\), not \(O(h)\) from moving to a nearest node. Thus \(\|dT\|+\|dK\|+\|d\Omega\|\le Ch^{4/3}\). Neither derivatives of measured waveforms nor derivative estimates on $C_*$ were used as data.

For absolute scales use the genuine curvature identity of the preceding sections. Define $r=R/N=T^{-1/2}$, $\zeta=Z/N=K^{-1/2}$, $U=\log(r\zeta)$, $D_s=\log(r/\zeta)$, and $w=\log N+U/3$. In the curvature convention of \eqref{curidentity},
\[
 \mathcal C=-6w''-6(w')^2-2U'w'-\tfrac16(U')^2-\tfrac12(D_s')^2+\tfrac12 r^2(\Omega')^2.
\]
The minus signs, positive Lorentzian twist term, and weight $N^2$ are essential. Thus each of $dr$, $d\zeta$, $dU$, $dD_s$, and $d\Omega$ has sup norm $O(h^{4/3})$. For $e=dw,u=dU,v=dD_s,o=d\Omega$, the exact two-world product contrast \eqref{curcontrast} is
\[
 d\mathcal C=-6e''-A_e e'-A_u u'-A_v v'+A_o o'+J_0,
\]
where \[
\begin{aligned}
 A_e&=6(w_1'+w_2')+2U_1', & A_u&=2w_2'+(U_1'+U_2')/6,\\
 A_v&=(D_{s,1}'+D_{s,2}')/2,& A_o&=r_2^2(\Omega_1'+\Omega_2')/2,\\
 J_0&=(r_1^2-r_2^2)(\Omega_1')^2/2 .
\end{aligned}
\] Uniform $C^1$ multipliers follow from true \(C^2\) caps, and \(\|J_0\|\le C\|dr\|\). All contrasts vanish on inner collar, e'(0)=0. For p=e,u,v,o, \(H(Ap')(y)=\int_0^y[A(x)-(y-x)A'(x)]p(x)dx\). Thus \(He''=e\). In the multiplier identity the upper endpoint has the factor $y-x$ and the lower endpoint has $p(0)=0$.
Consequently the exact product contrast implies
\[
 |e(y)|\le C\big(\|Hd\mathcal C\|+\|dr\|+\|u\|+\|v\|+\|o\|\big)
              +C\int_0^y |e(x)|\,dx .
\]
Volterra Gronwall yields
\[
 \|e\|\le C[\|Hd\mathcal C\|+\|dr\|+\|u\|+\|v\|+\|o\|]
 \le C(h^2/\Delta_\xi+h^{4/3}).
\]
Finally \(N=e^{w-U/3},R=Nr,Z=N\zeta\) are uniformly Lipschitz in their bounded log variables. Hence compatibility diameter of every scale and the joint max is \(O(h^{4/3}+h^2/\Delta_\xi)\). At fixed positive gap this gives $O(n^{-4/3})$. The compatible-world choice described above proves the upper risk bound. This does not extend to a sharp jointly closing-gap rate. No finite-tag sup-norm recovery of \(V\) is claimed.

\subsection{Exact physical alias for every predetermined design}\label{exact-physical-alias-for-every-predetermined-design}

Use the true common conformal retuning from \eqref{curgapV}, not a linearized record or independently adjusted sector potentials. Fix a closed positive-length subinterval strictly inside the free interval. Divide it into n+1 equal cells of length \(\ell\asymp1/(n+1)\); choose a fixed real nonzero smooth bump supported strictly inside $(0,1)$, normalized to sup norm one. Denote its scaled disjoint translates \(b_j\) (amplitude one, $j=1,\ldots,n+1$). For \(s\in\partial[-1,1]^{n+1}\), set
\[
 a_s=1+\gamma\ell^2\sum_j s_j b_j,\qquad (N,R,Z)=(a_s,R_0a_s,a_s),\quad \Omega=\Phi=\Psi=0.
\]
Disjoint supports make the \(C^2\) caps uniform in n and s: perturbation jets are $O(\gamma\ell^2)$, $O(\gamma\ell)$, \(O(\gamma)\). For small fixed $\gamma$ the positive bounds, genuine product slack, shift constraint, collars and common scalar slack all hold. Exact weighted curvature is \(\mathcal C_s=-6a_s''/a_s\), \(S=\sqrt{R_0}a_s\). Choose the single scalar in that world
\[
 V_s=\frac{\mu+(6\xi_0-1)a_s''/a_s}{a_s^2}-\mu.
\]
It is smooth, supported in the free interval and uniformly \(O(\gamma)\) in sup; choose $\gamma$ so \(\mu+V_s\ge\mu/2\). Its higher jets need not be uniform, which is explicitly allowed. The four first-coupling channels have $B=0$ and exactly baseline \(Q=\mu+m^2/R_0^2+l^2\). Hence their actual complex records agree for all times, not merely at tags. The fifth has $B=0$ and \(Q=\mu+\Delta_\xi\mathcal C_s\). All its records are real by the real PDE and real normalized driving ramp (normalization has removed the known drive amplitude). It provides at most n real tag values for an arbitrary predetermined design.

The map from the boundary of the cube to the vector of those real record values is continuous: $a_s$ and $a_s''$ vary continuously in sup, Q does too, and the exact Volterra kernel (or the upper half of the inherited primitive comparison) yields record continuity. The cube boundary is antipodally homeomorphic to $S^n$ by Euclidean radial normalization, with inverse normalization by the max norm. The Borsuk--Ulam theorem \cite{matousek2003} gives $s$ and $-s$ with identical fifth tag vector in $\mathbb R^n$ (if fewer tags, pad with zeros). No differentiability or full rank of this finite map is required; nonlinear scattering is included. All five tag vectors are therefore equal in the two legal worlds, even for channel-dependent tags and any finite choices of times on the prescribed window.

Since \(\max|s_j|=1\), the disjoint bumps ensure exact separation \(\|a_s-a_{-s}\|=2\gamma\ell^2\). Separations of N,R,Z are respectively that value, $R_0$ times that value, and that value. Half the separation is a lower bound for each separate minimax risk and for joint max loss. Thus \(c(n+1)^{-2}\) for every predetermined design. This is an existential exact alias, not a grid-rounded numerical pair; no local inverse-function or assumed rank of tag samples. All physical constraints, including the actual shared scalar and two curvature couplings, are met. Taking the infimum over designs preserves the lower bound. The proof does not assert anything about adaptive designs.

\subsection{Sharp restricted contract and the open full-prior gap}\label{sharp-restricted-contract-and-the-open-full-prior-gap}

\textbf{Sharp conformal subclass:} enforce only the extra geometry restrictions \(R/N=R_0, Z/N=1, \Omega=0\) known throughout. N is unknown with its original \(C^2\) caps, and $\Phi,\Psi$ and the merely continuous common V retain their original priors. In particular material is still not a calibrated known background; there is no Lipschitz assumption on it. The row contrast still gives \(\|Hd\mathcal C\|\le Ch^2/\Delta_\xi\) by \eqref{tag:primitive}, regardless of unknown electromagnetic coefficients. The exact curvature identity has constant $U,D_s$ and zero shift. Apply anchored integration to \(d\mathcal C=-6e''-6(w_1'+w_2')e'\), giving \(\|e\|\le C\|Hd\mathcal C\|\) by the same fixed-anchor Gronwall argument. Hence all three scale compatibility diameters are \(O(h^2)\) at fixed gap. The alias just constructed lies in this subclass. This completes the proof of Theorem~\ref{thm:tags}, including the sharp separate and joint noiseless finite-tag law \(\Theta(n^{-2})\) under this clearly narrower physical contract, with the original rough shared material and actual five channels. Inner and outer collars remain unchanged.

\textbf{Open full-prior estimate:} the missing step is a stronger common-grid estimate of the smooth optical-ratio combinations (and sufficiently accurate shift contribution in the curvature comparison). In the present proof, differentiating the exact Wronskian twice exposes both \(p'(y)L_*(y,y)\) and the backward singular \(p(x) E_j(y,x)c'_j(y-x)\). After the legitimate integrations by parts the term \(\|p\|\|\theta'\|_1=O(h^2/b)\) remains. On small stencils $b\asymp h$ this is \(O(h)\), not \(O(h^2)\); optimizing against the \(C^2\) averaging error $b^2$ produces 4/3. The phase correction also has this $h^2/b$ bound and the present shift estimate is only $O(h^{4/3})$. The coefficients of these terms depend on the full mode-specific phases and tails, not just on the common material, so the row inverse applied to raw rotated traces does not automatically cancel them. A sufficient sharp closure would show \(O(h^2)\) control on the optical-ratio nodal contrasts by exploiting correlations of these terms across the five channels, and sufficient shift control in the integrated curvature equation, rather than assuming a derivative bound on c or a uniform modulus of V. In particular replacing \(c'_j\) by a constant is invalid. The bound 4/3 does not demonstrate its own optimality; a physical exact tag alias with larger than order $n^{-2}$ separation would be needed to disprove the candidate sharp $n^{-2}$ rate.

To see why a \emph{bare} primitive norm plus smoothness cannot simply upgrade the averaging step, construct a \(C^\infty\) cell primitive p with disjoint cell bumps of height \(h^2\), sign chosen to match \(\theta'\) on each half of its support; p and p' vanish at every node and $p''$ is uniformly bounded. More precisely, with a nonnegative smooth cell bump \(B\) on \((0,1)\) of integral \(M_B>0\) and its scaled copies of height \(h^2\), each of the \(2m\) cells contributes \(h^3M_B/b^2\), so
\[
 \int\theta' p=2m h^3M_B/b^2=2M_B h^2/b.
\]
This holds for \(b=mh\). This is only a diagnostic for the isolated integration estimate; it is NOT a compatible five-channel physical alias. The full physical row relations and exact tag equations could enforce further cancellation. The diagnostic does not establish any lower bound for the sum of the residual terms, which may cancel.

\subsection{Scope and relation to earlier work}
The boundary-operator results of Eskin \cite{eskin2010} and Bellassoued
and Ben A\"icha \cite{bell2017} concern different data and regularity
contracts, rather than finitely many predetermined exact samples of a
prescribed ramp per sector. The conformal counterexamples of
Liimatainen and Oksanen \cite{liimatainen2022} address restricted
Dirichlet-to-Neumann maps; here the retuned single scalar cancels the
first coupling, while the positive-gap second curvature response
remains and the topological alias uses only its finite real dimension.
This is a distinction of observation contracts, not a priority claim.

Theorem~\ref{thm:tags} concerns the fixed canonical five channels and
fixed positive gap only. It supplies no sharp noisy finite-sampling,
adaptive-design, arbitrary-menu quantitative, closing-gap,
magnitude-only, scalar sup recovery, uncalibrated geometry or
probe-availability conclusion. The full-prior exponent remains open.
The two E05 checkers supplement the analytic argument with exact
symbolic tests of rank, physical retuning, the signed phase derivative,
nonconstant-tail convolution and moving endpoints, the tent identity,
and the isolated primitive residual. Neither checker computes a
Borsuk--Ulam collision or proves a uniform estimate. See the
reproducibility kit for authenticated inputs and replay instructions.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\clearpage\bibliographystyle{plain}
\bibliography{QCSR_E_Rev1,QCSR_E_Rev2_additions,QCSR_E_Rev3_additions,QCSR_E_Rev5_additions}
\end{document}